\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[width=154mm,top=28mm,bottom=28mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{16,66,98}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdfauthor={Fukuhiro Ueda},
  pdftitle={Half-rank twists and the local Langlands correspondence for GL(n)}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\Ql}{\overline{\Q}_{\ell}}
\newcommand{\Zl}{\overline{\Z}_{\ell}}
\newcommand{\Fl}{\overline{\F}_{\ell}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\WF}{W_F}
\newcommand{\IF}{I_F}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\W}{\mathcal W}
\newcommand{\ga}{\gamma_{\mathrm{RS}}}
\newcommand{\gw}{\gamma_{\mathrm W}}
\newcommand{\ea}{\varepsilon_{\mathrm{RS}}}
\newcommand{\ew}{\varepsilon_{\mathrm W}}
\newcommand{\LA}{L_{\mathrm{RS}}}
\newcommand{\LW}{L_{\mathrm W}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\red}{\mathrm r_\ell}
\newcommand{\St}{\operatorname{St}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\act}[2]{{}^{#1}\!#2}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}

\title[Half-rank twists and the local Langlands correspondence]{Half-rank twists and the\\ local Langlands correspondence for \(\GL_n\)}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{23 December 2026}

\begin{abstract}
Let \(F\) be a non-archimedean local field. Suppose that for every \(n\ge 1\) we are given a bijection from the set of irreducible \(n\)-dimensional representations of the Weil group of \(F\) onto the set of supercuspidal representations of \(\GL_n(F)\), taking determinants to central characters. We prove by purely local arguments that if these bijections match the Artin and Rankin--Selberg \(\gamma\)-factors of pairs of ranks \(n\) and \(r\) whenever \(2r\le n\), for one nontrivial additive character, then they match the \(L\)-, \(\varepsilon\)- and \(\gamma\)-factors of all pairs, and that the same holds for the bijection they induce between Frobenius-semisimple Weil--Deligne representations and irreducible smooth representations. This implication was previously known only as a consequence of the local converse theorem combined with the existence of the local Langlands correspondence, which is proved by global methods. Our proof twists a given parameter by a tamely ramified induced representation of large dimension and compares the two sides after reduction modulo a sequence of auxiliary primes.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The main result}
Let \(F\) be a non-archimedean local field with residue field of cardinality \(q\) and characteristic \(p\), and let \(\WF\) be its Weil group. For \(n\ge1\) put \(G_n=\GL_n(F)\). We write \(\G_n\) for the set of isomorphism classes of irreducible smooth complex representations of \(\WF\) of dimension \(n\), and \(\A_n\) for the set of isomorphism classes of irreducible supercuspidal complex representations of \(G_n\). Characters of \(F^\times\) and characters of \(\WF\) are identified by the reciprocity map of local class field theory, normalized so that uniformizers correspond to geometric Frobenius elements.

Jacquet's local converse conjecture was proved independently by Jingsong Chai~\cite{Chai} and by Jacquet and Liu~\cite{JL}. In particular, a supercuspidal representation of \(G_n\) is determined by its central character and by its \(\gamma\)-factors, in the sense of Jacquet, Piatetski-Shapiro and Shalika~\cite{JPSS}, against supercuspidal representations of \(G_r\) for \(1\le r\le n/2\). A family of bijections \(\G_n\to\A_n\), \(n\ge1\), which matches these factors with the corresponding factors of tensor products of representations of \(\WF\) is therefore already determined by the pairs of ranks \((n,r)\) with \(2r\le n\).

This raises a question that one meets in any attempt to construct the local Langlands correspondence for \(\GL_n\) by local means. Suppose that a candidate family of bijections has been shown to match \(\gamma\)-factors in this half-rank range. Does it follow, by local arguments alone, that it matches the local factors of \emph{all} pairs? The smallest pairs outside the range have ranks \((2,2)\) and \((3,2)\). The purpose of this paper is to answer the question affirmatively.

Fix a nontrivial additive character \(\psi\) of \(F\). We write \(\LA\), \(\ea\) and \(\ga\) for the Rankin--Selberg factors of a pair of representations of general linear groups, and \(\LW\), \(\ew\) and \(\gw\) for the Artin \(L\)-factor and the arithmetic \(\varepsilon\)- and \(\gamma\)-factors of a representation of \(\WF\). The normalizations are recalled in \S\ref{sec:prelim}.

\begin{theorem}\label{thm:main}
Suppose that for every \(n\ge 1\) we are given a bijection
\[
 A_n\colon \G_n\longrightarrow\A_n
\]
such that the central character of \(A_n(V)\) is \(\det V\) for all \(V\in\G_n\). Write \(A(V)=A_n(V)\) for \(V\in\G_n\), and assume that
\begin{equation}\label{eq:hyp}
 \ga(s,A(V)\times A(U),\psi)=\gw(s,V\otimes U,\psi)
\end{equation}
for all integers \(n,r\ge1\) with \(2r\le n\) and all \(V\in\G_n\), \(U\in\G_r\). Then the following hold.
\begin{enumerate}
\item For every \(V\in\G_n\) and every character \(\chi\) of \(F^\times\),
\[
 A(V\chi)\simeq A(V)\chi\qquad\text{and}\qquad A(V^\vee)\simeq A(V)^\vee .
\]
\item For all \(n,r\ge1\), all \(V\in\G_n\) and \(U\in\G_r\), and every nontrivial additive character \(\psi'\) of \(F\),
\begin{align*}
 \LA(s,A(V)\times A(U))&=\LW(s,V\otimes U),\\
 \ea(s,A(V)\times A(U),\psi')&=\ew(s,V\otimes U,\psi'),\\
 \ga(s,A(V)\times A(U),\psi')&=\gw(s,V\otimes U,\psi').
\end{align*}
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:det}
In rank one, the condition on central characters says that \(A_1\) is the identity map. In rank \(n\ge2\) it is automatic if \eqref{eq:hyp} is assumed for all nontrivial additive characters: comparing \eqref{eq:hyp} for \(\psi\) and for \(x\mapsto\psi(ax)\), with \(U\) the trivial character and \(a\in F^\times\), gives \(\omega_{A(V)}(a)=\det V(a)\) by the formulas \eqref{eq:change} and (W3) below.
\end{remark}

The bijections \(A_n\) extend in the usual way, through the classifications of Zelevinsky and Langlands, to bijections between Frobenius-semisimple Weil--Deligne representations of dimension \(n\) and irreducible smooth representations of \(G_n\). In \S\ref{sec:WD} we show that, under the hypotheses of Theorem~\ref{thm:main}, the extended correspondence matches the local factors of all pairs (Theorem~\ref{thm:WD}).

\subsection{Relation to the local Langlands correspondence}
As a statement, Theorem~\ref{thm:main} is already known if one allows global methods. Indeed, let \(B=(B_n)_{n\ge1}\) be the classical local Langlands correspondence. Its compatibility with the local factors of all pairs follows from the work of Laumon, Rapoport and Stuhler in positive characteristic and from the work of Harris--Taylor and Henniart in characteristic zero; see \cite[\S\S1.1--1.3]{Hen02} and \cite[\S5]{Hen06}. One proves \(A_n=B_n\) by induction on \(n\). The case \(n=1\) is the condition on central characters. Let \(n\ge2\) and suppose that \(A_r=B_r\) for all \(r<n\). For \(V\in\G_n\), the representations \(A_n(V)\) and \(B_n(V)\) have the same central character and, by \eqref{eq:hyp} for \(A\) and the compatibility of \(B\), the same \(\gamma\)-factors against every supercuspidal representation of \(G_r\) with \(2r\le n\). Hence \(A_n(V)\simeq B_n(V)\) by the converse theorem.

In this argument the local factors of the pairs outside the half-rank range are supplied by \(B\), and thus ultimately by global methods. In the present paper they are obtained directly from \eqref{eq:hyp}. Consequently, a local construction of the correspondence only has to establish the equality of \(\gamma\)-factors for pairs of ranks \((n,r)\) with \(2r\le n\).

\subsection{Strategy of the proof}\label{sec:strategy}
Formal consequences of \eqref{eq:hyp} and of the converse theorem are that \(A\) commutes with twists by characters and with contragredients (Lemma~\ref{lem:twists}), that it matches the \(L\)-factors of supercuspidal pairs (Lemma~\ref{lem:L}), and that it commutes with those automorphisms of \(\C\) which fix \(\sqrt q\) and the values of \(\psi\) (Proposition~\ref{prop:equiv}). It remains to compare \(\varepsilon\)-factors, and one reduces at once to parameters whose determinant has finite order. Let \(V\in\G_n\) and \(U\in\G_r\) be of this kind and put \(\pi=A(V)\), \(\tau=A(U)\). In the variable \(X=q^{1/2-s}\), the quotient
\[
 E_{V,U}(X)=\frac{\ea(s,\pi\times\tau,\psi)}{\ew(s,V\otimes U,\psi)}=cX^{k}
\]
is a monomial, where \(k\in\Z\) and \(c\) is an element of absolute value one of a cyclotomic field. We have to show that \(c=1\) and \(k=0\).

To bring the pair \((\pi,\tau)\) within reach of \eqref{eq:hyp} one has to raise the rank of \(\pi\). Parabolic induction does not help. If \(\chi_1,\dots,\chi_m\) are characters of \(F^\times\), the induced representation \(\pi\times\chi_1\times\dots\times\chi_m\) is not supercuspidal, so that \eqref{eq:hyp} says nothing about it, and the multiplicativity of \(\gamma\)-factors,
\[
 \ga(s,(\pi\times\chi_1\times\dots\times\chi_m)\times\tau,\psi)
   =\ga(s,\pi\times\tau,\psi)\prod_{i=1}^{m}\ga(s,\chi_i\times\tau,\psi),
\]
merely returns the factor we started with. We use instead a supercuspidal representation of larger rank which is related to \(\pi\) only modulo an auxiliary prime \(\ell\ne p\). Let \(d\) be the order of \(q\) in \(\F_\ell^\times\), let \(F_d/F\) be the unramified extension of degree \(d\), and let
\[
 T=\Ind_{W_{F_d}}^{\WF}\theta ,
\]
where \(\theta\) is a tamely ramified character of \(W_{F_d}\) of order \(\ell\). For suitable \(\ell\), the representation \(V\otimes T\) is irreducible of dimension \(nd\), so that \(\Pi=A(V\otimes T)\) is a supercuspidal representation of \(G_{nd}\), and \eqref{eq:hyp} applies to the pair \((\Pi,\tau)\) as soon as \(2r\le nd\). Since \(\theta\) is trivial modulo \(\ell\), the reduction of \(T\) modulo \(\ell\) is the sum of the characters \(\nu^i\), \(0\le i<d\), where \(\nu=|\cdot|_F\). This suggests that the reduction of \(\Pi\) modulo \(\ell\) should be
\begin{equation}\label{eq:intro-red}
 \red(\Pi)\simeq\St(\red(\pi),d),
\end{equation}
the cuspidal, non-supercuspidal \(\Fl\)-representation of \(G_{nd}\) with supercuspidal support \(\red(\pi)\nu^i\), \(0\le i<d\), and that, modulo \(\ell\),
\begin{equation}\label{eq:intro-cong}
\begin{aligned}
 \ga(s,\Pi\times\tau,\psi)&\equiv\prod_{i=0}^{d-1}\ga(s+i,\pi\times\tau,\psi),\\
 \gw(s,V\otimes T\otimes U,\psi)&\equiv\prod_{i=0}^{d-1}\gw(s+i,V\otimes U,\psi).
\end{aligned}
\end{equation}
The second congruence is elementary (Proposition~\ref{prop:Weilred}), and the first follows from \eqref{eq:intro-red} by the work of Kurinczuk and Matringe on Rankin--Selberg factors modulo \(\ell\) (Lemma~\ref{lem:RSred}). Together with \eqref{eq:hyp} for the pair \((V\otimes T,U)\) they give
\begin{equation}\label{eq:intro-prod}
 \prod_{i=0}^{d-1}E_{V,U}(q^{-i}X)\equiv1\pmod\ell .
\end{equation}

Two problems remain. First, no compatibility of \(A\) with reduction modulo \(\ell\) is assumed, so that \eqref{eq:intro-red} has to be proved. We begin by determining the number \(h\) of terms in the supercuspidal support of \(\red(\Pi)\). To this end we count in two ways the orbit of the inertial class of \(\Pi\) under the automorphisms of \(\C\) which act on the roots of unity of \(\ell\)-power order and fix those of order prime to \(\ell\). On the Weil side the orbit has \((\ell-1)/d\) elements (Proposition~\ref{prop:orbit}). On the other side, the theory of types shows that it has \(\ell^{b-1}(\ell-1)/h\) elements, where \(\ell^b\) is the order of the \(\ell\)-primary part of the character of a finite field attached to \(\Pi\) (Proposition~\ref{prop:count}). As \(\ell\nmid nd\), this forces \(h=d\). Hence \(\red(\Pi)\simeq\St(\red(\rho),d)\) for some supercuspidal representation \(\rho\) of \(G_n\) with the same central character as \(\pi\), and \eqref{eq:intro-cong} holds with \(\rho\) in place of \(\pi\). Taking \(U\) trivial, one finds that the parameter of \(\rho\) has the same conductor as \(V\), which leaves only finitely many possibilities for \(\rho\) as \(\ell\) varies. Applying \eqref{eq:intro-prod} to the pairs of ranks \((n,r)\) with \(2r\le n\), where \eqref{eq:hyp} is available, and then the converse theorem, we obtain \(\rho\simeq\pi\) for all but finitely many of our primes (Theorem~\ref{thm:reduction}).

Second, \eqref{eq:intro-prod} by itself only shows that \(k=0\) and \(c^d\equiv1\) modulo \(\ell\). To recover \(c\) we let \(\ell\) run through a sequence of primes \(\ell_j\equiv-1\pmod{j!}\). For such primes \(d\) is odd, and the Frobenius at \(\ell\) acts on any given cyclotomic field as complex conjugation once \(j\) is large. Since \(|c|=1\), this gives \(c^{\ell+1}\equiv1\), whereas \(c^{\ell-1}\equiv1\) because \(d\) divides \(\ell-1\). Thus \(c\equiv1\) modulo infinitely many primes, and \(c=1\) (Lemma~\ref{lem:extract}).

We note that the argument uses the hypothesis \eqref{eq:hyp} in arbitrarily large ranks, but only over the field \(F\). No family of bijections over extensions of \(F\) is required; finite extensions of \(F\) enter only through the inductivity of the local constants on the Weil side.

\subsection{Local inputs}\label{sec:inputs}
The proof is local in the following sense. Besides local class field theory, it relies on the results listed below.
\begin{itemize}
\item[(a)] The existence and the basic properties of the local constants \(\ew\), which are recalled in \S\ref{sec:weilfactors}. We take them from the local proof of Langlands \cite[Theorem~A]{Lan}. For the algebraic part of his argument see \cite{KZ}, and for his first and second main lemmas, over fields of either characteristic, see \cite[Theorem~1.1]{U1} and \cite[Theorem~1.1 and \S14]{U2}. We use nothing about \(\ew\) beyond the properties (W1)--(W5) of \S\ref{sec:weilfactors}.
\item[(b)] The local theory of Rankin--Selberg convolutions \cite{JPSS} and the local converse theorem in the form given in~\cite[Theorem~1.3]{JL}.
\item[(c)] The theory of \(\ell\)-modular representations of \(G_n\) due to Vign\'eras \cite{Vig} and M\'inguez--S\'echerre \cite{MS14}, and the reduction modulo \(\ell\) of Rankin--Selberg factors due to Kurinczuk--Matringe \cite{KM}.
\item[(d)] The theory of types for \(G_n\), in the form given by Dotto \cite[\S\S2--3]{Dot}; the results which we use are proved there without recourse to the Jacquet--Langlands correspondence.
\item[(e)] The existence of infinitely many primes \(\ell\equiv-1\pmod M\) for every integer \(M\ge1\). This is a statement about \(\Q\), unrelated to \(F\). It is a special case of Dirichlet's theorem on primes in arithmetic progressions, whose classical proof rests on the non-vanishing of Dirichlet \(L\)-functions at \(s=1\) and uses no functional equation.
\end{itemize}
Neither the existence of the local Langlands correspondence nor a global functional equation is used.

\subsection{Organization}
In \S\ref{sec:prelim} we recall the local factors, state the converse theorem, and derive the formal consequences of \eqref{eq:hyp}. In \S\ref{sec:primes} we introduce the auxiliary primes and the tame twist \(V\otimes T\). The supercuspidal support of the reduction of \(A(V\otimes T)\) is determined in \S\ref{sec:types}, and the congruences \eqref{eq:intro-cong} are proved in \S\ref{sec:tworeductions}. The proof of Theorem~\ref{thm:main} is completed in \S\ref{sec:proof}. Weil--Deligne representations are treated in \S\ref{sec:WD}.

\section{Local factors and first consequences of the hypothesis}\label{sec:prelim}

\subsection{Notation}\label{sec:notation}
Throughout, \(\Phi\in\WF\) is a geometric Frobenius element and \(\IF\) is the inertia subgroup of \(\WF\). Representations of \(\WF\) are complex, finite-dimensional and smooth, that is, trivial on an open subgroup of \(\IF\). We write \(\nu\) for the unramified character of \(\WF\) with \(\nu(\Phi)=q^{-1}\); under reciprocity it is the normalized absolute value \(|\cdot|_F\) of \(F^\times\). For \(z\in\C^\times\) we write \(\chi_z\) for the unramified character with \(\chi_z(\Phi)=z\). If \(H\) is a representation of \(\WF\) and \(\chi\) is a character, then \(H\chi=H\otimes\chi\), and \(H^\vee\) is the dual of \(H\).

For a smooth representation \(\pi\) of \(G_n\) and a character \(\chi\) of \(F^\times\) we put \(\pi\chi=\pi\otimes(\chi\circ\det)\). We write \(\pi^\vee\) for the contragredient of \(\pi\) and \(\omega_\pi\) for its central character. Parabolic induction is normalized by means of the positive square root \(\sqrt q\), and \(\pi_1\times\dots\times\pi_m\) denotes the representation induced from \(\pi_1\otimes\dots\otimes\pi_m\) along the standard upper block triangular parabolic subgroup. We let \(N_n\) be the group of upper triangular unipotent matrices in \(G_n\) and \(Z_n\) the center of \(G_n\).

If \(g\) is an automorphism of the field \(\C\) and \(H\) is a complex representation of a group, then \(\act gH\) denotes the representation obtained from \(H\) by extension of scalars along \(g\); if \(H\) is finite-dimensional, its character is the composite of \(g\) with the character of \(H\). We write \(\mu_\infty\subset\C^\times\) for the group of all roots of unity and \(\mu_{p^\infty}\) for the subgroup of those of \(p\)-power order. The field \(\Q(\mu_\infty)\) contains \(\sqrt q\).

We use the variables
\[
 t=q^{-s},\qquad X=q^{1/2-s}=\sqrt q\,t .
\]
All local factors considered below are rational functions of \(X\), and equalities between them are equalities in \(\C(X)\). Replacing \(s\) by \(s+i\) amounts to replacing \(X\) by \(q^{-i}X\). An automorphism of \(\C\) acts on \(\C(X)\) through the coefficients.

\subsection{Factors of representations of the Weil group}\label{sec:weilfactors}
Let \(\psi\) be a nontrivial additive character of \(F\). For a representation \(H\) of \(\WF\) put
\[
 \LW(s,H)=\det\bigl(1-t\Phi\mid H^{\IF}\bigr)^{-1},
\]
and let \(\ew(s,H,\psi)\) be the local constant of the representation \(H\nu^{s}\), formed with \(\psi\) and with the Haar measure on \(F\) which is self-dual for \(\psi\); its existence is the theorem of Langlands \cite[Theorem~A]{Lan}, see \S\ref{sec:inputs}(a). It is a monomial
\begin{equation}\label{eq:exponent}
 \ew(s,H,\psi)=cX^{k},\qquad c\in\C^\times,\quad k=a(H)+n(\psi)\dim H,
\end{equation}
where \(a(H)\) is the Artin conductor exponent of \(H\) and \(n(\psi)\) is the largest integer \(m\) such that \(\psi\) is trivial on \(\mathfrak p_F^{-m}\), \(\mathfrak p_F\) being the maximal ideal of the ring of integers \(\mathcal O_F\) of \(F\). We put
\begin{equation}\label{eq:gamma}
 \gw(s,H,\psi)=\ew(s,H,\psi)\,\frac{\LW(1-s,H^\vee)}{\LW(s,H)} .
\end{equation}
We shall use the following standard properties.
\begin{itemize}
\item[(W1)] The factors \(\LW\), \(\ew\) and \(\gw\) are multiplicative in exact sequences. In particular \(\ew\) and \(\gw\) extend to virtual representations.
\item[(W2)] If \(\chi\) is a character of \(\WF\), then \(\ew(s,\chi,\psi)\) and \(\gw(s,\chi,\psi)\) are the factors of Tate's local functional equation for the corresponding character of \(F^\times\).
\item[(W3)] For \(a\in F^\times\) let \(\psi_a(x)=\psi(ax)\). Then
\[
 \gw(s,H,\psi_a)=\det H(a)\,|a|_F^{(\dim H)(s-1/2)}\,\gw(s,H,\psi).
\]
\item[(W4)] One has \(\gw(s,H,\psi)\,\gw(1-s,H^\vee,\psi^{-1})=1\), and \(\gw(s,H\chi_z,\psi)\) is obtained from \(\gw(s,H,\psi)\) by substituting \(zX\) for \(X\). The same holds for \(\ew\).
\item[(W5)] Let \(K/F\) be a finite separable extension, let \(\psi_K=\psi\circ\Tr_{K/F}\), and let \(D\) be a virtual representation of \(W_K\) of dimension zero. Then
\begin{equation}\label{eq:ind}
 \gw(s,\Ind_{W_K}^{\WF}D,\psi)=\gamma_{\mathrm W,K}(s,D,\psi_K),
\end{equation}
where the right-hand side is formed over the field \(K\). The same holds for \(\ew\).
\end{itemize}
Property (W5) is the induction law of Langlands \cite[Theorem~A]{Lan}. In it, the Artin \(L\)-factor is inductive in every degree, whereas the \(\varepsilon\)-factor of an induced representation involves a constant raised to the power \(\dim D\), which disappears in dimension zero. If \(K\) has residue field of cardinality \(Q=q^{f}\), the natural variable for \(K\) is \(Q^{1/2-s}=X^{f}\), so that the factors over \(K\) are again rational functions of \(X\).

We recall the explicit form of (W2). Let \(K\) be a non-archimedean local field with ring of integers \(\mathcal O_K\), maximal ideal \(\mathfrak p_K\) and residue field of cardinality \(Q\). Let \(\Psi\) be a nontrivial additive character of \(K\), and define \(n(\Psi)\) as above. Let \(\lambda\) be a character of \(K^\times\) with conductor exponent \(a\ge0\), and choose \(c\in K^\times\) of valuation \(a+n(\Psi)\). Then
\begin{equation}\label{eq:tategeneral}
 \varepsilon_{\mathrm W,K}(s,\lambda,\Psi)=Q^{-a/2}\,\mathfrak g(\lambda,\Psi)\,\bigl(Q^{1/2-s}\bigr)^{a+n(\Psi)},
 \qquad
 \mathfrak g(\lambda,\Psi)=\sum_{u}\lambda^{-1}(u/c)\,\Psi(u/c),
\end{equation}
where \(u\) runs over \(\mathcal O_K^\times/(1+\mathfrak p_K^{a})\) if \(a\ge1\), and \(\mathfrak g(\lambda,\Psi)=\lambda(c)\) if \(a=0\). Moreover
\begin{equation}\label{eq:gaussproduct}
 \mathfrak g(\lambda,\Psi)\,\mathfrak g(\lambda^{-1},\Psi)=\lambda(-1)\,Q^{a}.
\end{equation}

\subsection{Rankin--Selberg factors}\label{sec:rsfactors}
A smooth representation of \(G_n\) of finite length is said to be \emph{of Whittaker type} if its space of \(\psi\)-Whittaker functionals is one-dimensional. Irreducible generic representations are of Whittaker type, and so are the representations parabolically induced from them. For representations \(\pi\) of \(G_n\) and \(\tau\) of \(G_r\) of Whittaker type we write
\[
 \LA(s,\pi\times\tau),\qquad \ea(s,\pi\times\tau,\psi),\qquad\ga(s,\pi\times\tau,\psi)
\]
for the factors defined in \cite[\S2]{JPSS}. Let \(\pi^\iota\) be the representation \(g\mapsto\pi({}^tg^{-1})\) on the space of \(\pi\); it is of Whittaker type, and it is isomorphic to \(\pi^\vee\) if \(\pi\) is irreducible. The three factors are related as in \eqref{eq:gamma}, with \(H^\vee\) replaced by the pair \((\pi^\iota,\tau^\iota)\), and \(\ea\) is a monomial in \(X\). When \(n\ge r\), the factor \(\ga\) is characterized by the functional equation
\begin{equation}\label{eq:fe}
 \widetilde\Psi=\omega_\tau(-1)^{n-1}\,\ga(s,\pi\times\tau,\psi)\,\Psi ,
\end{equation}
in which \(\Psi\) runs through the zeta integrals of the pair \((\pi,\tau)\) and \(\widetilde\Psi\) is the corresponding dual integral. Thus the sign \(\omega_\tau(-1)^{n-1}\) is not included in \(\ga\). When \(n<r\) we put \(\ga(s,\pi\times\tau,\psi)=\ga(s,\tau\times\pi,\psi)\), and similarly for \(\LA\) and \(\ea\). We shall use the following properties.
\begin{itemize}
\item[(R1)] If \(\pi\) and \(\tau\) have central characters, then for \(a\in F^\times\),
\begin{equation}\label{eq:change}
 \ga(s,\pi\times\tau,\psi_a)=\omega_\pi(a)^{r}\,\omega_\tau(a)^{n}\,|a|_F^{nr(s-1/2)}\,\ga(s,\pi\times\tau,\psi).
\end{equation}
\item[(R2)] One has
\begin{align}
 \ga(s,\pi\times\tau,\psi)\,\ga(1-s,\pi^\iota\times\tau^\iota,\psi^{-1})&=1,\label{eq:dual}\\
 \ga(s,\pi\chi\times\tau,\psi)&=\ga(s,\pi\times\tau\chi,\psi)\label{eq:twist}
\end{align}
for every character \(\chi\) of \(F^\times\), and \(\ga(s,\pi\chi_z\times\tau,\psi)\) is obtained from \(\ga(s,\pi\times\tau,\psi)\) by substituting \(zX\) for \(X\).
\item[(R3)] If \(\pi_1,\dots,\pi_m\) are essentially square-integrable representations, for instance supercuspidal representations, then by \cite[Theorem~3.1]{JPSS}
\begin{equation}\label{eq:mult}
 \ga(s,(\pi_1\times\dots\times\pi_m)\times\tau,\psi)=\prod_{i=1}^{m}\ga(s,\pi_i\times\tau,\psi),
\end{equation}
and the same holds in the second variable. Moreover, if \(\pi'\) is the generic irreducible subquotient of a representation \(\pi\) of Whittaker type, then
\begin{equation}\label{eq:subq}
 \ga(s,\pi'\times\tau,\psi)=\ga(s,\pi\times\tau,\psi).
\end{equation}
\item[(R4)] For \(n=r=1\) the Rankin--Selberg factors of \((\chi,\chi')\) are the factors of Tate's local functional equation for the character \(\chi\chi'\). By (W2), they are equal to the factors of \(\chi\otimes\chi'\) on the Weil side.
\item[(R5)] If \(\pi\) and \(\tau\) are supercuspidal, then by \cite[Proposition~8.1]{JPSS}
\begin{equation}\label{eq:cuspL}
 \LA(s,\pi\times\tau)^{-1}=\prod_{z}(1-zt),
\end{equation}
where \(z\) runs over the complex numbers such that \(\tau\simeq\pi^\vee\chi_z\). In particular \(\LA(s,\pi\times\tau)=1\) if \(n\ne r\).
\end{itemize}
The equality \eqref{eq:subq} is proved as follows. Write \(\pi'=\pi_1/\pi_0\) with subrepresentations \(\pi_0\subset\pi_1\subset\pi\). The functor of \(\psi\)-twisted coinvariants along \(N_n\) is exact, and the coinvariants of \(\pi\) and of \(\pi'\) are both one-dimensional. Hence a nonzero Whittaker functional on \(\pi\) vanishes on \(\pi_0\) and is nonzero on \(\pi_1\), so that the Whittaker model of \(\pi'\) is contained in that of \(\pi\). The functional equation \eqref{eq:fe} of the pair \((\pi,\tau)\) therefore restricts to that of \((\pi',\tau)\). The same argument applies in the second variable.

\subsection{The local converse theorem}\label{sec:converse}
\begin{theorem}[Chai and, independently, Jacquet--Liu]\label{thm:converse}
Let \(n\ge2\) and let \(\pi_1\), \(\pi_2\) be supercuspidal representations of \(G_n\) with the same central character. Suppose that
\[
 \ga(s,\pi_1\times\tau,\psi)=\ga(s,\pi_2\times\tau,\psi)
\]
for every integer \(r\) with \(1\le r\le n/2\) and every supercuspidal representation \(\tau\) of \(G_r\). Then \(\pi_1\simeq\pi_2\).
\end{theorem}

In \cite[Theorem~1.3]{JL} the \(\gamma\)-factors are assumed to coincide for all irreducible generic representations \(\tau\) of \(G_r\), \(1\le r\le n/2\). This follows from the assumption of Theorem~\ref{thm:converse}: such a \(\tau\) is the generic irreducible subquotient of a representation induced from supercuspidal representations of groups \(G_{r'}\) with \(r'\le r\), and (R3), applied in the second variable, expresses \(\ga(s,\pi_i\times\tau,\psi)\) as the product of the \(\gamma\)-factors of \(\pi_i\) against these supercuspidal representations.

\subsection{Twists, duals and \texorpdfstring{\(L\)}{L}-factors}\label{sec:twists}
From now on, \(A=(A_n)_{n\ge1}\) is a family of bijections satisfying the hypotheses of Theorem~\ref{thm:main}. By (W3), \eqref{eq:change} and the condition on central characters, the two sides of \eqref{eq:hyp} are multiplied by the same factor when \(\psi\) is replaced by \(\psi_a\). Hence \eqref{eq:hyp} holds for every nontrivial additive character of \(F\).

\begin{lemma}\label{lem:twists}
For every \(V\in\G_n\) and every character \(\chi\) of \(F^\times\),
\[
 A(V\chi)\simeq A(V)\chi\qquad\text{and}\qquad A(V^\vee)\simeq A(V)^\vee .
\]
\end{lemma}
\begin{proof}
We argue by induction on \(n\). For \(n=1\) both assertions hold because \(A_1\) is the identity. Let \(n\ge2\) and assume the lemma in all ranks smaller than \(n\). Let \(r\le n/2\) and \(U\in\G_r\). By \eqref{eq:hyp}, the induction hypothesis and \eqref{eq:twist},
\begin{align*}
 \ga(s,A(V\chi)\times A(U),\psi)
 &=\gw(s,V\otimes U\chi,\psi)
  =\ga(s,A(V)\times A(U\chi),\psi)\\
 &=\ga(s,A(V)\times A(U)\chi,\psi)
  =\ga(s,A(V)\chi\times A(U),\psi).
\end{align*}
The representations \(A(V\chi)\) and \(A(V)\chi\) both have central character \((\det V)\chi^{n}\). Since \(A_r\) is surjective, Theorem~\ref{thm:converse} gives \(A(V\chi)\simeq A(V)\chi\). Similarly, by \eqref{eq:hyp} for \(\psi\) and \(\psi^{-1}\), (W4), the induction hypothesis and \eqref{eq:dual},
\begin{align*}
 \ga(s,A(V^\vee)\times A(U),\psi)
 &=\gw(s,V^\vee\otimes U,\psi)
  =\gw(1-s,V\otimes U^\vee,\psi^{-1})^{-1}\\
 &=\ga(1-s,A(V)\times A(U)^\vee,\psi^{-1})^{-1}
  =\ga(s,A(V)^\vee\times A(U),\psi),
\end{align*}
and \(A(V^\vee)\) and \(A(V)^\vee\) both have central character \((\det V)^{-1}\). Theorem~\ref{thm:converse} gives \(A(V^\vee)\simeq A(V)^\vee\).
\end{proof}

\begin{lemma}\label{lem:L}
For all \(n,r\ge1\) and all \(V\in\G_n\), \(U\in\G_r\),
\[
 \LA(s,A(V)\times A(U))=\LW(s,V\otimes U).
\]
\end{lemma}
\begin{proof}
A power of \(\Phi\) centralizes the finite group \(V(\IF)\), hence acts on \(V\) by a scalar; the same holds for \(U\). Therefore \(\Phi\) acts semisimply on \((V\otimes U)^{\IF}=\Hom_{\IF}(V^\vee,U)\), and its eigenspace for the eigenvalue \(z\) is \(\Hom_{\WF}(V^\vee\chi_z,U)\), which has dimension one if \(U\simeq V^\vee\chi_z\) and is zero otherwise. Thus
\begin{equation}\label{eq:poles}
 \LW(s,V\otimes U)^{-1}=\prod_{z}(1-zt),
\end{equation}
where \(z\) runs over the complex numbers such that \(U\simeq V^\vee\chi_z\). By Lemma~\ref{lem:twists} and the injectivity of \(A\), these are exactly the \(z\) for which \(A(U)\simeq A(V)^\vee\chi_z\), and the assertion follows from \eqref{eq:cuspL}.
\end{proof}

\subsection{Reduction to determinants of finite order}\label{sec:coeff}
\begin{lemma}\label{lem:finiteorder}
The following assertions hold.
\begin{enumerate}
\item Every \(V\in\G_n\) is of the form \(V_0\chi_z\) with \(z\in\C^\times\) and \(V_0\in\G_n\) of determinant of finite order.
\item If \(V\in\G_n\) has determinant of finite order, then \(V\) has finite image. In particular the character of \(V\) takes its values in \(\Q(\mu_\infty)\), and the central character of \(A(V)\) has finite order.
\item It suffices to prove part \textup{(2)} of Theorem~\ref{thm:main} for \(\psi'=\psi\) and for \(V\), \(U\) with determinants of finite order.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The character \(\det V\) has finite order on \(\IF\). Choosing \(z\) with \(z^{n}=\det V(\Phi)\), the determinant of \(V_0=V\chi_z^{-1}\) is trivial on \(\Phi\) and of finite order on \(\IF\).

(2) Let \(m\ge1\) be such that \(\Phi^m\) centralizes \(V(\IF)\). Then \(V(\Phi^m)\) is a scalar \(c\), and \(c^{n}=\det V(\Phi^m)\) is a root of unity. Hence \(V(\WF)\) is generated by the finite group \(V(\IF)\) and an element of finite order normalizing it.

(3) By (W3), \eqref{eq:change} and the condition on central characters, both sides of the identities for \(\varepsilon\) and \(\gamma\) are multiplied by the same factor when \(\psi\) is replaced by \(\psi_a\); the \(L\)-factors do not depend on \(\psi\). By (1) and Lemma~\ref{lem:twists}, we may write \(V=V_0\chi_z\) and \(U=U_0\chi_w\) with \(A(V)\simeq A(V_0)\chi_z\) and \(A(U)\simeq A(U_0)\chi_w\). By (W4) and (R2), the factors of the pairs \((V,U)\) and \((A(V),A(U))\) are obtained from those of \((V_0,U_0)\) and \((A(V_0),A(U_0))\) by substituting \(zwX\) for \(X\).
\end{proof}

\subsection{Automorphisms of the coefficient field}\label{sec:auto}
We now study the action of automorphisms of \(\C\) on the local factors. We begin with the form of Brauer's theorem in dimension zero that we need.

\begin{lemma}\label{lem:brauer}
Let \(\Gamma\) be a finite solvable group. The group of virtual complex representations of \(\Gamma\) of dimension zero is generated by the elements \(\Ind_B^\Gamma(\lambda-1)\), where \(B\) is a subgroup of \(\Gamma\) and \(\lambda\) is a one-dimensional character of \(B\).
\end{lemma}
\begin{proof}
By Brauer's theorem, every virtual representation of dimension zero is an integral combination \(\sum_i n_i\Ind_{B_i}^{\Gamma}\lambda_i\) with \(\sum_i n_i[\Gamma:B_i]=0\), hence is the sum of \(\sum_i n_i\Ind_{B_i}^\Gamma(\lambda_i-1)\) and \(\sum_i n_i\bigl(\Ind_{B_i}^\Gamma1-[\Gamma:B_i]\,1\bigr)\). It therefore suffices to treat the elements \(\Ind_B^\Gamma 1-[\Gamma:B]\,1\). We do so by induction on the index \([\Gamma:B]\), for all pairs \((\Gamma,B)\) simultaneously.

If \(B\) is not maximal, choose a subgroup \(B\subsetneq B'\subsetneq\Gamma\) and write
\[
 \Ind_B^\Gamma1-[\Gamma:B]\,1=\Ind_{B'}^\Gamma\bigl(\Ind_B^{B'}1-[B':B]\,1\bigr)+[B':B]\bigl(\Ind_{B'}^\Gamma1-[\Gamma:B']\,1\bigr);
\]
the induction hypothesis applies to both terms. Suppose that \(B\) is maximal. Replacing \(\Gamma\) by its image in the group of permutations of \(\Gamma/B\) and inflating, we may assume that \(\Gamma\) acts faithfully on \(\Gamma/B\); this action is primitive because \(B\) is maximal. A minimal normal subgroup \(P\) of \(\Gamma\) is then elementary abelian and transitive, hence regular, so that \(\Gamma=P\rtimes B\) and \(\Ind_B^\Gamma1\simeq\C[P]\), with \(P\) acting by translation and \(B\) by conjugation. Decomposing \(\C[P]\) under \(P\), we find
\[
 \Ind_B^\Gamma 1=1+\sum_{\lambda}\Ind_{P\rtimes B_\lambda}^{\Gamma}\tilde\lambda ,
\]
where \(\lambda\) runs over representatives of the \(B\)-orbits of nontrivial characters of \(P\), \(B_\lambda\) is the stabilizer of \(\lambda\), and \(\tilde\lambda\) is the extension of \(\lambda\) to \(P\rtimes B_\lambda\) which is trivial on \(B_\lambda\). The index of \(P\rtimes B_\lambda\) is the cardinality of the orbit of \(\lambda\), which is smaller than \(|P|=[\Gamma:B]\). Writing
\(\Ind_{P\rtimes B_\lambda}^{\Gamma}\tilde\lambda-[B:B_\lambda]\,1\) as the sum of \(\Ind_{P\rtimes B_\lambda}^{\Gamma}(\tilde\lambda-1)\) and \(\Ind_{P\rtimes B_\lambda}^{\Gamma}1-[B:B_\lambda]\,1\), we conclude by the induction hypothesis.
\end{proof}

\begin{lemma}\label{lem:arithcoeff}
Let \(H\) be a representation of \(\WF\) with finite image, and write \(\ew(s,H,\psi)=cX^{k}\).
\begin{enumerate}
\item The coefficient \(c\) lies in \(\Q(\mu_\infty)\) and is a unit at every finite place of \(\Q(\mu_\infty)\) of residue characteristic different from \(p\). The polynomial \(\LW(s,H)^{-1}\in\C[X]\) has constant term \(1\), and its coefficients are integral at these places.
\item For every automorphism \(g\) of \(\C\) fixing \(\sqrt q\),
\[
 g\bigl(\gw(s,H,\psi)\bigr)=\gw(s,\act gH,g\circ\psi),
\]
and likewise for \(\ew\) and \(\LW\).
\end{enumerate}
\end{lemma}
\begin{proof}
The eigenvalues of \(\Phi\) on \(H^{\IF}\) are roots of unity and \(t=q^{-1/2}X\), which gives the assertions on \(\LW(s,H)=\det(1-t\Phi\mid H^{\IF})^{-1}\). It remains to treat \(\ew\).

The representation \(H\) factors through \(\Gal(L/F)\) for a finite Galois extension \(L/F\), and this group is solvable because of the ramification filtration. By Lemma~\ref{lem:brauer} there are intermediate fields \(K_i\), characters \(\lambda_i\) of \(W_{K_i}\) of finite order and integers \(n_i\) such that \(H-(\dim H)1=\sum_i n_i\Ind_{W_{K_i}}^{\WF}(\lambda_i-1)\). By (W1) and (W5),
\[
 \ew(s,H,\psi)=\ew(s,1,\psi)^{\dim H}\prod_i\left(\frac{\varepsilon_{\mathrm W,K_i}(s,\lambda_i,\psi_{K_i})}{\varepsilon_{\mathrm W,K_i}(s,1,\psi_{K_i})}\right)^{n_i}.
\]
The same decomposition holds for \(\act gH\), with \(\lambda_i\) replaced by \(g\circ\lambda_i\), and \((g\circ\psi)_{K_i}=g\circ\psi_{K_i}\). Both assertions are thus reduced to the case of a character \(\lambda\) of finite order of \(K^\times\), where \(K/F\) is finite and separable, with residue field of cardinality \(Q=q^{f}\). In this case we use \eqref{eq:tategeneral}. The sum \(\mathfrak g(\lambda,\Psi)\) is an integral combination of roots of unity, it is a unit away from \(p\) by \eqref{eq:gaussproduct}, and \(g(\mathfrak g(\lambda,\Psi))=\mathfrak g(g\circ\lambda,g\circ\Psi)\). Finally \(Q^{1/2}=(\sqrt q)^{f}\) lies in \(\Q(\mu_\infty)\), is a unit away from \(p\), and is fixed by \(g\).
\end{proof}

\begin{lemma}\label{lem:rsauto}
Let \(\pi\) and \(\tau\) be supercuspidal representations of \(G_n\) and \(G_r\), and let \(g\) be an automorphism of \(\C\) fixing \(\sqrt q\). Then
\[
 g\bigl(\ga(s,\pi\times\tau,\psi)\bigr)=\ga(s,\act g\pi\times\act g\tau,g\circ\psi),
\]
and likewise for \(\ea\) and \(\LA\).
\end{lemma}
\begin{proof}
We may assume \(n\ge r\). Put \(\psi'=g\circ\psi\). Composition with \(g\) is a bijection from the Whittaker model \(\W(\pi,\psi)\) onto \(\W(\act g\pi,\psi')\), and from \(\W(\tau,\psi^{-1})\) onto \(\W(\act g\tau,\psi'^{-1})\). We recall the zeta integrals of \cite[\S2]{JPSS}. For \(W\in\W(\pi,\psi)\) and \(W'\in\W(\tau,\psi^{-1})\),
\[
 \Psi(s,W,W')=\int_{N_r\backslash G_r}W\!\begin{pmatrix}h&\\&1_{n-r}\end{pmatrix}W'(h)\,|\det h|_F^{\,s-(n-r)/2}\,dh\qquad(n>r),
\]
and for \(n=r\) and a Schwartz--Bruhat function \(\phi\) on \(F^n\),
\[
 \Psi(s,W,W',\phi)=\int_{N_n\backslash G_n}W(h)\,W'(h)\,\phi(e_nh)\,|\det h|_F^{\,s}\,dh,\qquad e_n=(0,\dots,0,1).
\]
Decomposing the domain of integration according to the valuation of \(\det h\), we write the zeta integral as a formal Laurent series \(\sum_{k}c_kX^{k}\), where \(c_k\) is \(q^{k(n-r-1)/2}\) times the integral of \(W\,W'\), respectively of \(W\,W'\,\phi(e_n\,\cdot\,)\), over the set \(\{|\det h|_F=q^{-k}\}\). Since \(\pi\) is supercuspidal, the functions in \(\W(\pi,\psi)\) are compactly supported modulo \(Z_nN_n\). It follows that on this set the integrand is locally constant and compactly supported modulo \(N_r\). Hence \(c_k\) is a finite sum of values of the integrand multiplied by volumes, which are rational for a suitable normalization of the invariant measure. As \(g\) fixes \(\sqrt q\), replacing \((W,W',\phi)\) by \((g\circ W,g\circ W',g\circ\phi)\) replaces \(c_k\) by \(g(c_k)\).

The series \(\sum_kc_kX^k\) is the expansion at \(X=0\) of a rational function. The dual integral is formed in the same way, with an additional integration over a space of matrices when \(n>r+1\), from the functions \(h\mapsto W(w_n{}^th^{-1})\) and \(h\mapsto W'(w_r{}^th^{-1})\), where \(w_n\) and \(w_r\) are the longest Weyl elements, and from the Fourier transform \(\widehat\phi\) of \(\phi\) with respect to \(\psi\) and its self-dual measure. Its integrand has the same support property, and the dual integral is the expansion at \(X=\infty\) of a rational function. The Fourier transform is a finite sum involving values of \(\psi\) and a power of \(\sqrt q\), so that \(g\circ\widehat\phi\) is the Fourier transform of \(g\circ\phi\) with respect to \(\psi'\). Applying \(g\) to the coefficients of the functional equation \eqref{eq:fe} for \((W,W',\phi)\), we therefore obtain the functional equation for \((g\circ W,g\circ W',g\circ\phi)\) with respect to \(\psi'\), in which \(g(\ga(s,\pi\times\tau,\psi))\) appears in place of \(\ga(s,\act g\pi\times\act g\tau,\psi')\); note that \(\omega_\tau(-1)=\pm1\). Since the zeta integrals do not all vanish, this proves the assertion for \(\ga\). The assertion for \(\LA\) follows from \eqref{eq:cuspL}, because \(\act g(\pi^\vee\chi_z)\simeq(\act g\pi)^\vee\chi_{g(z)}\), and the assertion for \(\ea\) follows from the other two.
\end{proof}

\begin{proposition}\label{prop:equiv}
Let \(V\in\G_n\) and \(U\in\G_r\) have determinants of finite order.
\begin{enumerate}
\item For every automorphism \(g\) of \(\C\) which fixes \(\sqrt q\) and fixes \(\mu_{p^\infty}\) pointwise,
\begin{equation}\label{eq:equiv}
 A(\act gV)\simeq\act g{A(V)} .
\end{equation}
\item Write \(\ea(s,A(V)\times A(U),\psi)=c_1X^{k_1}\) and \(\ew(s,V\otimes U,\psi)=c_2X^{k_2}\). Then \(c_1\) and \(c_2\) lie in \(\Q(\mu_\infty)\) and have absolute value \(1\).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Note that \(g\circ\psi=\psi\), since \(\psi\) takes its values in \(\mu_{p^\infty}\). We argue by induction on \(n\); the case \(n=1\) is clear. Let \(n\ge2\). The representations \(A(\act gV)\) and \(\act g{A(V)}\) both have central character \(g\circ\det V\). Let \(\tau\) be a supercuspidal representation of \(G_r\), \(r\le n/2\); we have to show that the two representations have the same \(\gamma\)-factor against \(\tau\). By (R2) we may twist \(\tau\) by an unramified character and so assume that \(\omega_\tau\) has finite order. Then \(\tau=\act g{A(U)}\) for some \(U\in\G_r\) with determinant of finite order, and \(\tau\simeq A(\act gU)\) by the induction hypothesis. By \eqref{eq:hyp}, Lemma~\ref{lem:arithcoeff} and Lemma~\ref{lem:rsauto},
\begin{align*}
 \ga(s,A(\act gV)\times\tau,\psi)
 &=\gw(s,\act gV\otimes\act gU,\psi)
  =g\bigl(\gw(s,V\otimes U,\psi)\bigr)\\
 &=g\bigl(\ga(s,A(V)\times A(U),\psi)\bigr)
  =\ga(s,\act g{A(V)}\times\tau,\psi).
\end{align*}
Theorem~\ref{thm:converse} gives \eqref{eq:equiv}.

(2) For \(c_2\), the first assertion is Lemma~\ref{lem:arithcoeff}(1). Let \(g\) be an automorphism of \(\C\) fixing \(\Q(\mu_\infty)\) pointwise. By Lemma~\ref{lem:finiteorder}(2) we have \(\act gV\simeq V\) and \(\act gU\simeq U\), hence \(\act g{A(V)}\simeq A(V)\) and \(\act g{A(U)}\simeq A(U)\) by (1). By Lemma~\ref{lem:rsauto}, \(g\) fixes \(c_1\). Since \(\Q(\mu_\infty)\) is the fixed field of the group of all such \(g\), we get \(c_1\in\Q(\mu_\infty)\).

Let now \(g\) be complex conjugation. A supercuspidal representation with unitary central character is unitarizable, so that \(\act g{A(V)}\simeq A(V)^\vee\) and \(\act g{A(U)}\simeq A(U)^\vee\); moreover \(g\circ\psi=\psi^{-1}\). By Lemma~\ref{lem:rsauto} and \eqref{eq:dual},
\[
 \overline{c_1}\,X^{k_1}=\ea(s,A(V)^\vee\times A(U)^\vee,\psi^{-1})=\ea(1-s,A(V)\times A(U),\psi)^{-1}=c_1^{-1}X^{k_1},
\]
that is, \(|c_1|=1\). The same argument, with Lemma~\ref{lem:arithcoeff}(2) and (W4), gives \(|c_2|=1\).
\end{proof}

\section{Auxiliary primes and a tame twist}\label{sec:primes}

\subsection{Reduction modulo \texorpdfstring{\(\ell\)}{l}}\label{sec:redmod}
For every prime \(\ell\ne p\) we fix an isomorphism of fields \(\C\simeq\Ql\), by means of which we identify \(\C\) with \(\Ql\). The isomorphisms chosen for different primes need not be related. Let \(\Zl\) be the ring of integers of \(\Ql\) and \(\Fl\) its residue field. A complex number is called \emph{\(\ell\)-integral} if it lies in \(\Zl\), and an \emph{\(\ell\)-unit} if it lies in \(\Zl^\times\). The reduction of an \(\ell\)-integral number \(x\) is denoted by \(\bar x\in\Fl\).

The Gauss valuation of a nonzero polynomial in \(\Ql[X]\) is the minimum of the valuations of its coefficients. It extends to a valuation of the field \(\Ql(X)=\C(X)\), whose valuation ring has residue field \(\Fl(X)\). A rational function \(f\) is called \emph{\(\ell\)-integral} if it lies in this valuation ring, and an \emph{\(\ell\)-unit} if it is a unit of it. An \(\ell\)-integral function \(f\) can be written \(f=P_1/P_2\) with \(P_1,P_2\in\Zl[X]\) and \(\overline{P_2}\ne0\), and its reduction is \(\bar f=\overline{P_1}/\overline{P_2}\in\Fl(X)\). Reduction is a ring homomorphism, it maps \(\ell\)-units to nonzero elements, and it is compatible with the substitutions \(X\mapsto aX\) for \(\ell\)-units \(a\in\C\). Since \(X\) remains an indeterminate, an identity between rational functions may be reduced without regard to the poles of its specializations.

For example, let \(H\) be a representation of \(\WF\) with finite image. By Lemma~\ref{lem:arithcoeff}(1), the rational functions \(\LW(s,H)\), \(\ew(s,H,\psi)\) and \(\gw(s,H,\psi)\) are \(\ell\)-units for every prime \(\ell\ne p\).

\subsection{The primes}\label{sec:theprimes}
We choose a strictly increasing sequence of primes \(\ell_1<\ell_2<\cdots\), different from \(p\), such that
\begin{equation}\label{eq:primes}
 \ell_j\equiv-1\pmod{j!}\qquad(j\ge1),
\end{equation}
and we let \(d_j\) be the order of \(q\) in \(\F_{\ell_j}^\times\). Such a sequence exists because every residue class \(-1\bmod M\) contains infinitely many primes; see \S\ref{sec:inputs}(e).

\begin{lemma}\label{lem:prime}
The integers \(d_j\) tend to infinity. For all sufficiently large \(j\), the integer \(d_j\) is odd and divides \((\ell_j-1)/2\). For every integer \(M\ge1\), the integers \(d_j\) and \(M\) are coprime for all sufficiently large \(j\).
\end{lemma}
\begin{proof}
If \(d_j\le B\), then \(\ell_j\) divides \(\prod_{i=1}^{B}(q^i-1)\), which happens for finitely many \(j\) only. Let \(j\) be so large that \(8p\) divides \(j!\), so that \(\ell_j\equiv-1\pmod{8p}\). If \(p=2\), then \(2\) is a square modulo \(\ell_j\) because \(\ell_j\equiv-1\pmod 8\). If \(p\) is odd, quadratic reciprocity gives
\[
 \left(\frac{p}{\ell_j}\right)=(-1)^{\frac{p-1}2\cdot\frac{\ell_j-1}2}\left(\frac{\ell_j}{p}\right)=(-1)^{\frac{p-1}2}\left(\frac{-1}{p}\right)=1,
\]
since \((\ell_j-1)/2\) is odd. In both cases \(q\) is a square modulo \(\ell_j\), and therefore \(d_j\) divides \((\ell_j-1)/2\), which is odd. Finally, if \(2M\) divides \(j!\), then \((\ell_j-1)/2\equiv-1\pmod M\), so that \((\ell_j-1)/2\) and its divisor \(d_j\) are prime to \(M\).
\end{proof}

The next lemma is the device by which a monomial is recovered from the congruences satisfied by a product of its translates.

\begin{lemma}\label{lem:extract}
Let \(c\in\Q(\mu_\infty)^\times\) with \(|c|=1\), let \(k\in\Z\), and put \(R(X)=cX^{k}\). Suppose that for infinitely many indices \(j\), with \(\ell=\ell_j\) and \(d=d_j\),
\begin{equation}\label{eq:power}
 \prod_{i=0}^{d-1}\overline{R(q^{-i}X)}=1\qquad\text{in }\Fl(X).
\end{equation}
Then \(R=1\).
\end{lemma}
\begin{proof}
The nonzero algebraic number \(c\) is an \(\ell\)-unit for all but finitely many primes \(\ell\), so that the left-hand side of \eqref{eq:power} is defined for almost all \(j\). The product \(\prod_{i}R(q^{-i}X)\) is equal to \(c^{d}q^{-kd(d-1)/2}X^{kd}\). Comparing the orders at \(X=0\) in \eqref{eq:power}, we get \(kd=0\), hence \(k=0\), and then \(\bar c^{\,d}=1\). In particular \(\bar c^{\,\ell-1}=1\).

Choose \(M\ge1\) with \(c\in\Q(\mu_M)\), and let \(j\ge M\) be one of the given indices, so that \(\ell\equiv-1\pmod M\). Let \(\mathfrak l\) be the prime of \(\Q(\mu_M)\) above \(\ell\) defined by the inclusion \(\Q(\mu_M)\subset\C=\Ql\). The Frobenius automorphism at \(\mathfrak l\) maps every \(\zeta\in\mu_M\) to \(\zeta^{\ell}=\zeta^{-1}\); it is therefore the restriction of complex conjugation, and it maps \(c\) to \(c^{-1}\) because \(|c|=1\). As it induces \(x\mapsto x^{\ell}\) on the residue field of \(\mathfrak l\), we obtain \(\bar c^{\,\ell}=\bar c^{\,-1}\), that is, \(\bar c^{\,\ell+1}=1\). Together with \(\bar c^{\,\ell-1}=1\) this gives \(\bar c^{\,2}=1\), and then \(\bar c=1\) because \(\bar c^{\,d}=1\) and \(d\) is odd for large \(j\) by Lemma~\ref{lem:prime}.

Thus the algebraic number \(c-1\) lies in a prime ideal above \(\ell_j\) for infinitely many \(j\). A nonzero algebraic number is a unit at all but finitely many primes. Hence \(c=1\).
\end{proof}

\subsection{A tame twist}\label{sec:tame}
Fix an integer \(n\ge2\) and a representation \(V\in\G_n\) whose determinant \(\omega\) has finite order. By Lemma~\ref{lem:finiteorder}, \(V\) has finite image. Let \(\ell=\ell_j\) be one of the primes \eqref{eq:primes} and let \(d=d_j\). By Lemma~\ref{lem:prime}, the following conditions hold for all sufficiently large \(j\), and we assume them from now on:
\begin{equation}\label{eq:coprime}
 d\ \text{is odd},\qquad d>n,\qquad d\mid\tfrac{\ell-1}{2},\qquad \gcd\bigl(d,np(q-1)\bigr)=1,\qquad \ell\nmid 2np\,|V(\WF)| .
\end{equation}
Note that \(\ell\nmid q-1\) because \(d>1\), and \(\ell\nmid d\) because \(d\mid\ell-1\).

Let \(F_d/F\) be the unramified extension of degree \(d\). The tame quotient of \(\IF\) is isomorphic to \(\varprojlim\F_{q^m}^\times\), and conjugation by \(\Phi^{-1}\) acts on it by \(x\mapsto x^{q}\). Let \(\theta_0\) be a character of \(\IF\) of order \(\ell\); it factors through the tame quotient. Its conjugates under the powers of \(\Phi\) are the characters \(\theta_0^{q^i}\), \(0\le i<d\), which are pairwise distinct because \(q\) has order \(d\) modulo \(\ell\). In particular \(\theta_0\) is fixed by \(\Phi^d\), and it extends to a unique character \(\theta\) of \(W_{F_d}\) with \(\theta(\Phi^d)=1\). The character \(\theta\) has order \(\ell\). We put
\begin{equation}\label{eq:tame}
 T_\ell=\Ind_{W_{F_d}}^{\WF}\theta,\qquad S_\ell=V\otimes T_\ell,\qquad N=nd .
\end{equation}

For \(u\in\Z_\ell^\times\) let \(\sigma_u\) be an automorphism of \(\C\) which acts on the roots of unity of \(\ell\)-power order by \(\zeta\mapsto\zeta^{u}\) and fixes the roots of unity of order prime to \(\ell\). It exists because \(\Gal(\Q(\mu_\infty)/\Q)\) is the product of the groups \(\Z_{\ell'}^\times\) over all primes \(\ell'\), and every automorphism of \(\Q(\mu_\infty)\) extends to \(\C\). Since \(\ell\nmid2p\), the automorphism \(\sigma_u\) fixes \(\mu_{p^\infty}\) pointwise and fixes \(\sqrt q\), which lies in \(\Q(\mu_{4p})\). For a representation \(H\) we write \(\act uH\) for \(\act{\sigma_u}H\). We write \([P]_{\nr}\) for the class of a representation \(P\) up to twists by unramified characters.

\begin{proposition}\label{prop:orbit}
With the notation and the assumptions above, the following assertions hold.
\begin{enumerate}
\item The representation \(T_\ell\) is irreducible of determinant \(1\), and \(S_\ell\) is irreducible of determinant \(\omega^{d}\).
\item For \(u,v\in\Z_\ell^\times\), the representation \(\act u{S_\ell}\) is an unramified twist of \(\act v{S_\ell}\) if and only if the class of \(uv^{-1}\) in \(\F_\ell^\times\) lies in the subgroup generated by \(q\).
\item Let \(\Pi_\ell=A(S_\ell)\). Then
\begin{equation}\label{eq:orbit}
 \#\bigl\{[\act u{\Pi_\ell}]_{\nr}:u\in\Z_\ell^\times\bigr\}=\frac{\ell-1}{d}.
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The restriction of \(T_\ell\) to \(\IF\) is the sum of the pairwise distinct characters \(\theta_0^{q^i}\), \(0\le i<d\), which are permuted transitively by \(\Phi\); hence \(T_\ell\) is irreducible. The product of these characters is \(\theta_0^{(q^d-1)/(q-1)}=1\), because \(\ell\) divides \(q^d-1\) but not \(q-1\). In a basis adapted to the induction, \(T_\ell(\Phi)\) is the product of the matrix of a cyclic permutation of order \(d\) and of a diagonal matrix whose entries are \(1,\dots,1,\theta(\Phi^d)\). Its determinant is \((-1)^{d-1}\theta(\Phi^d)=1\), as \(d\) is odd. Hence \(\det T_\ell=1\).

By Clifford theory, the restriction of \(V\) to \(\IF\) is a direct sum of pairwise inequivalent irreducible representations \(\sigma_k\), \(k\in\Z/e\Z\), where \(\sigma_k\) is the conjugate of \(\sigma_0\) by \(\Phi^k\) and \(e\) divides \(n\); the multiplicities are one because the quotient of the stabilizer of \(\sigma_0\) by \(\IF\) is cyclic. Let \(I_0\subset\IF\) be the kernel of \(V|_{\IF}\). Its index divides \(|V(\WF)|\) and is prime to \(\ell\) by \eqref{eq:coprime}, so that \(\theta_0|_{I_0}\) still has order \(\ell\), and the characters \(\theta_0^{q^i}|_{I_0}\), \(0\le i<d\), are pairwise distinct. The restriction of \(S_\ell\) to \(\IF\) is the sum of the representations \(\sigma_k\otimes\theta_0^{q^i}\). On \(I_0\) such a representation is a multiple of \(\theta_0^{q^i}\); hence an isomorphism \(\sigma_k\otimes\theta_0^{q^i}\simeq\sigma_{k'}\otimes\theta_0^{q^{i'}}\) implies \(i=i'\), and then \(k=k'\). So the \(de\) constituents of \(S_\ell|_{\IF}\) are pairwise inequivalent. Conjugation by \(\Phi\) permutes them through \((k,i)\mapsto(k+1,i-1)\) on \(\Z/e\Z\times\Z/d\Z\), and this permutation is transitive because \(\gcd(e,d)=1\). Therefore \(S_\ell\) is irreducible, and \(\det S_\ell=(\det V)^{d}(\det T_\ell)^{n}=\omega^{d}\).

(2) The character of \(V\) takes its values in the field generated by the roots of unity of order \(|V(\WF)|\), which is prime to \(\ell\); hence \(\act uV\simeq V\) and \(\act u{S_\ell}\simeq V\otimes\Ind_{W_{F_d}}^{\WF}\theta^{u}\). The restriction of this representation to \(I_0\) is the sum of the characters \(\theta_0^{uq^i}|_{I_0}\), \(0\le i<d\), each with multiplicity \(n\), and it is not changed by an unramified twist. Hence, if \(\act u{S_\ell}\) is an unramified twist of \(\act v{S_\ell}\), then \(u\equiv vq^{i}\pmod\ell\) for some \(i\). Conversely, if \(u\equiv vq^{i}\pmod\ell\), then \(\theta^{u}=(\theta^{v})^{q^i}\) is the conjugate of \(\theta^{v}\) by a power of \(\Phi\), so that the two induced representations are isomorphic and \(\act u{S_\ell}\simeq\act v{S_\ell}\).

(3) Since \(\sigma_u\) fixes \(\sqrt q\) and \(\mu_{p^\infty}\), and \(\det S_\ell\) has finite order, Proposition~\ref{prop:equiv}(1) gives \(\act u{\Pi_\ell}\simeq A(\act u{S_\ell})\). By Lemma~\ref{lem:twists} and the injectivity of \(A_N\), the representation \(\act u{\Pi_\ell}\) is an unramified twist of \(\act v{\Pi_\ell}\) if and only if \(\act u{S_\ell}\) is an unramified twist of \(\act v{S_\ell}\). By (2), the number of classes is the index of the subgroup generated by \(q\) in \(\F_\ell^\times\), which is \((\ell-1)/d\).
\end{proof}

\section{The supercuspidal support of a reduction modulo \texorpdfstring{\(\ell\)}{l}}\label{sec:types}

In this section we compute the orbit \eqref{eq:orbit} in a second way, by the theory of types, and deduce the shape of the reduction of \(\Pi_\ell\) modulo \(\ell\). The results of \S\S\ref{sec:modular}--\ref{sec:levelzero} are independent of the family \(A\).

\subsection{Modular representations}\label{sec:modular}
Let \(\ell\ne p\) be a prime. By the identification \(\C=\Ql\) of \S\ref{sec:redmod}, complex representations of \(G_N\) are \(\Ql\)-representations. An irreducible smooth \(\Ql\)-representation \(P\) of \(G_N\) is \emph{integral} if it admits a \(G_N\)-stable \(\Zl\)-lattice; the semisimplification of the reduction of such a lattice does not depend on the lattice and is denoted by \(\red(P)\). An irreducible smooth \(\Fl\)-representation of \(G_N\) is \emph{cuspidal} if its proper Jacquet modules vanish, and \emph{supercuspidal} if it is not a subquotient of a representation induced from a proper parabolic subgroup. Parabolic induction of \(\Fl\)-representations is normalized by means of the reduction of \(\sqrt q\), and \(\bar\nu\) denotes the reduction of the character \(\nu\). We shall use the following facts; see \cite[Chapitres~II et III]{Vig} and \cite[\S2]{KM} for (M1)--(M3).
\begin{itemize}
\item[(M1)] An irreducible cuspidal \(\Ql\)-representation of \(G_N\) is integral if and only if its central character is integral. In particular it is integral if its central character has finite order.
\item[(M2)] If \(P\) is an integral irreducible cuspidal \(\Ql\)-representation of \(G_N\), then \(\red(P)\) is irreducible and cuspidal.
\item[(M3)] Every irreducible cuspidal \(\Fl\)-representation of \(G_N\) is of the form \(\red(P)\) for an integral irreducible cuspidal \(\Ql\)-representation \(P\).
\item[(M4)] Every irreducible \(\Fl\)-representation of \(G_N\) is a subquotient of \(\sigma_1\times\dots\times\sigma_h\) for supercuspidal representations \(\sigma_i\) which are unique up to permutation \cite[Th\'eor\`eme~8.16]{MS14}. The multiset \(\{\sigma_1,\dots,\sigma_h\}\) is its \emph{supercuspidal support}.
\item[(M5)] For a supercuspidal \(\Fl\)-representation \(\sigma\) of \(G_a\) and an integer \(h\ge1\), let \(\St(\sigma,h)\) be the generic irreducible subquotient of
\[
 \sigma\times\sigma\bar\nu\times\dots\times\sigma\bar\nu^{\,h-1}.
\]
Every irreducible cuspidal \(\Fl\)-representation of \(G_N\) is isomorphic to \(\St(\sigma,h)\) for an integer \(h\ge1\) and a supercuspidal representation \(\sigma\) of \(G_{N/h}\) \cite[Th\'eor\`eme~6.14]{MS14}; this is the split case of the result of \cite{MS14}, in which the character attached there to \(\sigma\) is \(\bar\nu\).
\end{itemize}
For an irreducible cuspidal \(\Fl\)-representation \(\bar\rho\simeq\St(\sigma,h)\) we write \(h(\bar\rho)=h\). It is the number of terms of the supercuspidal support of \(\bar\rho\), counted with multiplicities, and \(\bar\rho\) is supercuspidal if and only if \(h(\bar\rho)=1\).

\subsection{Types and the level zero part}\label{sec:levelzero}
Let \(P\) be a supercuspidal complex representation of \(G_N\). By \cite[Theorem~2.9]{Dot}, \(P\) contains a maximal simple type \((J,\lambda)\), which is unique up to conjugacy. We recall its structure; see \cite[\S2]{Dot}. There are a simple stratum with parameter field \(E=F[\beta]\), where \([E:F]\) divides \(N\) and \(E=F\) in level zero, and compact open subgroups \(H^1\subset J^1\subset J\) of \(G_N\) such that \(J^1\) is a normal pro-\(p\) subgroup of \(J\) and
\[
 J/J^1\simeq\GL_m(\F_Q),\qquad m=N/[E:F],\qquad Q=q^{f(E/F)},
\]
where \(\F_Q\) is the residue field of \(E\). The type has the form \(\lambda=\kappa\otimes\sigma\). Here \(\kappa\) is a \(\beta\)-extension of the unique irreducible representation \(\eta\) of \(J^1\) containing a simple character \(\theta\) of \(H^1\), and \(\sigma\) is the inflation of an irreducible cuspidal representation of \(\GL_m(\F_Q)\). We always take for \(\kappa\) the \(p\)-primary \(\beta\)-extension, that is, the unique \(\beta\)-extension of \(\eta\) whose determinant has \(p\)-power order \cite[Proposition~2.8]{Dot}. In level zero, \(J=\GL_N(\mathcal O_F)\), and \(\theta\) and \(\kappa\) are trivial.

By Green's parametrization, the irreducible cuspidal representations of \(\GL_m(\F_Q)\) correspond to the orbits \([\xi]\) of \(\Gal(\F_{Q^m}/\F_Q)\) on the set of regular characters \(\xi\colon\F_{Q^m}^\times\to\C^\times\), where \(\xi\) is called regular if its orbit has \(m\) elements. The character of the representation \(\sigma[\xi]\) attached to \([\xi]\) is \((-1)^{m-1}\) times the Deligne--Lusztig character of a pair \((\mathbf T,\xi)\), where \(\mathbf T\) is a maximal torus with \(\mathbf T(\F_Q)=\F_{Q^m}^\times\).

Fix \(\theta\) and an identification of \(J/J^1\) with \(\GL_m(\F_Q)\). Then \(P\) contains \(\kappa\otimes\sigma[\xi]\) for a unique orbit \([\xi]\), which we call the \emph{level zero part} of \(P\); compare \cite[\S3.2]{Dot}, where this invariant is made independent of the choices. We shall use the following fact; see \cite[Theorem~3.9]{Dot}.
\begin{itemize}
\item[(T1)] Let \(P'\) be another supercuspidal representation of \(G_N\) containing \(\theta\), and let \([\xi']\) be its level zero part with respect to the same choices. Then \(P'\) is an unramified twist of \(P\) if and only if \([\xi']=[\xi]\).
\end{itemize}

Let \(\ell\ne p\) be a prime. Write \(\xi=\xi_0\xi_\ell\), where \(\xi_0\) has order prime to \(\ell\) and \(\xi_\ell\) has order a power \(\ell^{b}\) of \(\ell\), and put
\begin{equation}\label{eq:m0}
 m_0=\min\bigl\{i\ge1:\xi_0^{Q^{i}}=\xi_0\bigr\}.
\end{equation}
Then \(m_0\) divides \(m\).

\begin{lemma}\label{lem:blocks}
Suppose that \(P\) is integral. Then \(h(\red(P))=m/m_0\).
\end{lemma}
\begin{proof}
By (M2) and (M5) we may write \(\red(P)\simeq\St(\sigma,h)\) with \(h=h(\red(P))\) and \(\sigma\) a supercuspidal representation of \(G_{N/h}\). The level zero part is also defined for \(\Fl\)-representations, and we compute that of \(\red(P)\) in two ways. By \cite[Lemma~3.8]{Dot}, it is the orbit of the reduction of \(\xi_0\). Reduction is injective on roots of unity of order prime to \(\ell\), so that this orbit has \(m_0\) elements. On the other hand, by the definition of the level zero part of a cuspidal representation which is not supercuspidal \cite[\S3.2 and Example~3.7]{Dot}, it is obtained from the level zero part of \(\sigma\) by composition with the norm \(\F_{Q^m}^\times\to\F_{Q^{m/h}}^\times\). Since \(\sigma\) is supercuspidal, its level zero part is an orbit of regular characters of \(\F_{Q^{m/h}}^\times\) \cite[Remark~3.11]{Dot}, and so has \(m/h\) elements. As the norm is surjective and commutes with \(x\mapsto x^{Q}\), the composite orbit also has \(m/h\) elements. Hence \(m_0=m/h\).
\end{proof}

\begin{proposition}\label{prop:count}
Let \(P\) be a supercuspidal representation of \(G_N\) with level zero part \([\xi]\), and let \(\ell^{b}\) be the order of \(\xi_\ell\). For every \(u\in\Z_\ell^\times\), the representation \(\act uP\) contains \(\theta\) and has level zero part \([\xi_0\xi_\ell^{u}]\). If \(b=0\), every \(\act uP\) is an unramified twist of \(P\). If \(b\ge1\), then
\begin{equation}\label{eq:count}
 \#\bigl\{[\act uP]_{\nr}:u\in\Z_\ell^\times\bigr\}=\frac{\ell^{b-1}(\ell-1)}{m/m_0}.
\end{equation}
\end{proposition}
\begin{proof}
The representation \(\act uP\) contains \(\act u\kappa\otimes\act u{\sigma[\xi]}\). The simple character \(\theta\) takes its values in \(\mu_{p^\infty}\), hence is fixed by \(\sigma_u\), and so is the isomorphism class of \(\eta\). The representation \(\act u\kappa\) is again a \(\beta\)-extension of \(\eta\), because the condition which defines \(\beta\)-extensions is invariant under automorphisms of \(\C\), and its determinant \(\sigma_u\circ\det\kappa\) has \(p\)-power order. Hence \(\act u\kappa\simeq\kappa\). Finally \(\act u{\sigma[\xi]}\simeq\sigma[\sigma_u\circ\xi]=\sigma[\xi_0\xi_\ell^{u}]\), by the equivariance of Deligne--Lusztig characters under automorphisms of \(\C\) \cite[Lemma~3.1]{SV}. This proves the first assertion.

If \(b=0\), the level zero part of \(\act uP\) is \([\xi]\) and (T1) applies. Suppose \(b\ge1\). By (T1), \(\act uP\) is an unramified twist of \(P\) if and only if \(\xi_0\xi_\ell^{u}=\xi^{Q^{i}}\) for some \(i\ge0\), that is, \(\xi_0^{Q^{i}}=\xi_0\) and \(\xi_\ell^{Q^{i}}=\xi_\ell^{u}\). The first condition means that \(i=m_0a\) for some integer \(a\), so that the stabilizer of \([P]_{\nr}\) is the set of \(u\) whose class modulo \(\ell^{b}\) lies in the subgroup generated by \(Q^{m_0}\). Since \(\xi\) is regular and \(\xi_0^{Q^{m_0a}}=\xi_0\), the smallest \(a\ge1\) with \(Q^{m_0a}\equiv1\pmod{\ell^{b}}\) is \(m/m_0\). Thus this subgroup of \((\Z/\ell^{b}\Z)^\times\) has order \(m/m_0\), which gives \eqref{eq:count}.
\end{proof}

\subsection{The reduction of \texorpdfstring{\(\Pi_\ell\)}{Pi}}\label{sec:application}
We return to the situation of \S\ref{sec:tame}. The central character \(\omega^{d}\) of \(\Pi_\ell=A(S_\ell)\) has finite order, so that \(\Pi_\ell\) is integral by (M1).

\begin{corollary}\label{cor:lifting}
There exists a supercuspidal complex representation \(\rho_\ell\) of \(G_n\) with central character \(\omega\) such that \(\red(\rho_\ell)\) is supercuspidal and
\begin{equation}\label{eq:support}
 \red(\Pi_\ell)\simeq\St\bigl(\red(\rho_\ell),d\bigr).
\end{equation}
\end{corollary}
\begin{proof}
Let \([\xi]\) be the level zero part of \(\Pi_\ell\) and keep the notation \(m\), \(m_0\), \(b\) of \S\ref{sec:levelzero}. By \eqref{eq:coprime}, the orbit \eqref{eq:orbit} has \((\ell-1)/d\ge2\) elements, so that \(b\ge1\) by Proposition~\ref{prop:count}. Comparing \eqref{eq:orbit} with \eqref{eq:count} and using Lemma~\ref{lem:blocks}, we find
\begin{equation}\label{eq:forcing}
 h\bigl(\red(\Pi_\ell)\bigr)=\frac{m}{m_0}=d\,\ell^{b-1}.
\end{equation}
Now \(m/m_0\) divides \(m\), which divides \(N=nd\), and \(\ell\) does not divide \(nd\) by \eqref{eq:coprime}. Hence \(b=1\) and \(h(\red(\Pi_\ell))=d\). By (M5), \(\red(\Pi_\ell)\simeq\St(\sigma,d)\) for a supercuspidal \(\Fl\)-representation \(\sigma\) of \(G_n\).

We next adjust the central character of \(\sigma\). Comparing central characters in \(\red(\Pi_\ell)\simeq\St(\sigma,d)\) gives
\[
 \bar\omega^{\,d}=\omega_\sigma^{\,d}\,\bar\nu^{\,nd(d-1)/2}=\omega_\sigma^{\,d},
\]
because the character \(\bar\nu\) of \(F^\times\) has order \(d\) and \(d\) is odd. Thus \(\omega_\sigma\bar\omega^{-1}\) is a character of \(F^\times\) with values in \(\Fl^\times\) of order dividing \(d\). As \(d\) is prime to \(p(q-1)\), such a character is unramified, hence a power of \(\bar\nu\), whose value at a uniformizer generates the group of \(d\)-th roots of unity of \(\Fl\). Replacing \(\sigma\) by \(\sigma\bar\nu^{\,i}\) permutes the terms of the supercuspidal support cyclically, hence does not change \(\St(\sigma,d)\), and multiplies \(\omega_\sigma\) by \(\bar\nu^{\,ni}\). Since \(n\) is prime to \(d\), we may therefore assume that \(\omega_\sigma=\bar\omega\).

By (M3) there is an integral supercuspidal representation \(\tilde\rho\) of \(G_n\) with \(\red(\tilde\rho)\simeq\sigma\). The character \(\omega\,\omega_{\tilde\rho}^{-1}\) has trivial reduction. On the units of \(F\) it has finite order, and this order is both a power of \(\ell\) and a divisor of the order of a finite quotient of \(\mathcal O_F^\times\), which is prime to \(\ell\) because \(\ell\nmid p(q-1)\); hence it is unramified. Its value at a uniformizer is an \(\ell\)-unit with reduction \(1\), and since \(\ell\nmid n\) it has an \(n\)-th root \(z\) with \(\bar z=1\), by Hensel's lemma. The representation \(\rho_\ell=\tilde\rho\chi_z\) has central character \(\omega\) and reduction \(\sigma\).
\end{proof}

At this stage \(\rho_\ell\) is not yet related to \(A(V)\). Note that the proof of Corollary~\ref{cor:lifting} uses the family \(A\) only through the orbit count \eqref{eq:orbit}; in particular it uses no correspondence in characteristic \(\ell\).

\section{Congruences between \texorpdfstring{\(\gamma\)}{gamma}-factors}\label{sec:tworeductions}

We keep the notation and the conventions of \S\ref{sec:redmod}.

\subsection{The Rankin--Selberg side}\label{sec:rsside}
\begin{lemma}\label{lem:RSred}
Let \(P\) and \(\tau\) be integral supercuspidal representations of \(G_N\) and \(G_r\), with \(N>r\), and let \(\rho_1,\dots,\rho_h\) be integral supercuspidal representations of \(G_{n_1},\dots,G_{n_h}\), where \(n_1+\dots+n_h=N\). Suppose that \(\red(P)\) is isomorphic to the generic irreducible subquotient of
\(\red(\rho_1)\times\dots\times\red(\rho_h)\). Then \(\ga(s,P\times\tau,\psi)\) and the \(\ga(s,\rho_i\times\tau,\psi)\) are \(\ell\)-units, and
\begin{equation}\label{eq:RScong}
 \overline{\ga(s,P\times\tau,\psi)}=\prod_{i=1}^{h}\overline{\ga(s,\rho_i\times\tau,\psi)} .
\end{equation}
\end{lemma}
\begin{proof}
We use the results of Kurinczuk and Matringe \cite{KM}. Their local factors are rational functions of a variable which differs from ours by a power of \(\sqrt q\) depending only on the ranks of the two groups; this does not affect the statements below, in which both sides involve the ranks \((N,r)\).

Put \(B=\rho_1\times\dots\times\rho_h\) and \(D=\red(\rho_1)\times\dots\times\red(\rho_h)\). These are representations of Whittaker type over \(\Ql\) and \(\Fl\) respectively, and \(B\) is a standard lift of \(D\) in the sense of \cite[Definition~2.24]{KM}, hence a Whittaker lift of \(D\) by \cite[Theorem~2.26]{KM}. In the same way \(P\) and \(\tau\) are Whittaker lifts of \(\red(P)\) and \(\red(\tau)\). By \cite[Theorem~3.13]{KM}, the \(\gamma\)-factors \(\ga(s,P\times\tau,\psi)\) and \(\ga(s,B\times\tau,\psi)\) are \(\ell\)-units, and their reductions are the \(\ell\)-modular \(\gamma\)-factors of the pairs \((\red(P),\red(\tau))\) and \((D,\red(\tau))\). These two modular factors are equal. Indeed, since \(\red(P)\) is the generic irreducible subquotient of \(D\), the argument which proves \eqref{eq:subq} applies over \(\Fl\) and shows that the functional equation of \((D,\red(\tau))\) restricts to that of \((\red(P),\red(\tau))\); compare \cite[\S4.1]{KM}. Hence
\begin{equation}\label{eq:fixedrank}
 \overline{\ga(s,P\times\tau,\psi)}=\overline{\ga(s,B\times\tau,\psi)} .
\end{equation}
Finally \(\ga(s,B\times\tau,\psi)=\prod_i\ga(s,\rho_i\times\tau,\psi)\) by \eqref{eq:mult}, and each factor on the right is an \(\ell\)-unit by \cite[Theorem~3.13]{KM} again.
\end{proof}

Let \(\Pi_\ell\) and \(\rho_\ell\) be as in Corollary~\ref{cor:lifting}, and let \(\tau\) be a supercuspidal representation of \(G_r\) with central character of finite order, where \(r<nd\). The representations \(\rho_\ell\nu^{i}\) are integral with reduction \(\red(\rho_\ell)\bar\nu^{\,i}\). By \eqref{eq:support} and the definition of \(\St\), Lemma~\ref{lem:RSred} applies with \(P=\Pi_\ell\) and \(\rho_{i+1}=\rho_\ell\nu^{i}\) for \(0\le i<d\), and gives
\begin{equation}\label{eq:auto}
 \overline{\ga(s,\Pi_\ell\times\tau,\psi)}=\prod_{i=0}^{d-1}\overline{\ga(s+i,\rho_\ell\times\tau,\psi)} .
\end{equation}
The rank \(r\) of \(\tau\) may be equal to \(n\) or larger than \(n\) here; only the inequality \(r<nd\) is needed.

\subsection{The Weil side}\label{sec:weilside}
\begin{lemma}\label{lem:Tate}
Let \(K\) be a non-archimedean local field with residue field of cardinality \(Q\), where \(\ell\) divides \(Q-1\). Let \(\lambda\) be a character of \(K^\times\) of finite order and \(\eta\) a character of \(K^\times\) of order dividing \(\ell\). Then for every nontrivial additive character \(\Psi\) of \(K\),
\begin{equation}\label{eq:tate}
 \overline{\gamma_{\mathrm W,K}(s,\lambda\eta,\Psi)}=\overline{\gamma_{\mathrm W,K}(s,\lambda,\Psi)} .
\end{equation}
\end{lemma}
\begin{proof}
By (W3), replacing \(\Psi\) by \(\Psi_a\) multiplies the quotient of the two \(\gamma\)-factors by \(\eta(a)\), whose reduction is \(1\). We may therefore assume that \(n(\Psi)=0\). Let \(\varpi\) be a uniformizer of \(K\) and put \(Y=Q^{-s}\); if \(Q=q^{f}\), then \(Y=(q^{-1/2}X)^{f}\) is the product of a power of \(X\) and an \(\ell\)-unit. For a character \(\alpha\) of \(K^\times\) of finite order and conductor exponent \(a\ge1\), formula \eqref{eq:tategeneral} with \(c=\varpi^{a}\) reads
\begin{equation}\label{eq:gauss}
 \gamma_{\mathrm W,K}(s,\alpha,\Psi)=\bigl(\alpha(\varpi)Y\bigr)^{a}\sum_{u\in(\mathcal O_K/\mathfrak p_K^{a})^\times}\alpha^{-1}(u)\,\Psi(u/\varpi^{a}),
\end{equation}
and for an unramified character \(\alpha\), with \(z=\alpha(\varpi)Y\),
\begin{equation}\label{eq:unram}
 \gamma_{\mathrm W,K}(s,\alpha,\Psi)=\frac{1-z}{1-Q^{-1}z^{-1}} .
\end{equation}

The character \(\eta\) is trivial on \(1+\mathfrak p_K\), which is a pro-\(p\) group, and its values reduce to \(1\). If \(\lambda\) and \(\lambda\eta\) are both ramified, they have the same conductor exponent, and \eqref{eq:tate} follows from \eqref{eq:gauss}. If they are both unramified, \eqref{eq:tate} follows from \eqref{eq:unram}. In the remaining case, let \(\alpha\) be the ramified one and \(\alpha'\) the unramified one among \(\lambda\) and \(\lambda\eta\). Then \(\alpha\) has conductor exponent \(1\), its restriction to \(\mathcal O_K^\times\) reduces to the trivial character, and \(\overline{\alpha(\varpi)}=\overline{\alpha'(\varpi)}\). The sum in \eqref{eq:gauss} reduces to the sum of a nontrivial additive character of the residue field over its nonzero elements, that is, to \(-1\). Hence, with \(z=\alpha'(\varpi)Y\), the reduction of \(\gamma_{\mathrm W,K}(s,\alpha,\Psi)\) is \(-\bar z\). On the other hand, since \(Q\equiv1\pmod\ell\), the reduction of \eqref{eq:unram} for \(\alpha'\) is
\[
 \frac{1-\bar z}{1-\bar z^{\,-1}}=-\bar z .
\]
This proves \eqref{eq:tate} in all cases.
\end{proof}

\begin{proposition}\label{prop:Weilred}
Let \(T_\ell\) be as in \eqref{eq:tame}. For every representation \(H\) of \(\WF\) with finite image,
\begin{equation}\label{eq:Weilred}
 \overline{\gw(s,H\otimes T_\ell,\psi)}=\prod_{i=0}^{d-1}\overline{\gw(s+i,H,\psi)} .
\end{equation}
\end{proposition}
\begin{proof}
Put \(T_0=\Ind_{W_{F_d}}^{\WF}1\) and let \(H_d\) be the restriction of \(H\) to \(W_{F_d}\). Since \(H\otimes T_\ell-H\otimes T_0=\Ind_{W_{F_d}}^{\WF}\bigl(H_d\otimes(\theta-1)\bigr)\) has dimension zero, (W5) gives
\begin{equation}\label{eq:projection}
 \frac{\gw(s,H\otimes T_\ell,\psi)}{\gw(s,H\otimes T_0,\psi)}
 =\frac{\gamma_{\mathrm W,F_d}(s,H_d\otimes\theta,\psi_{F_d})}{\gamma_{\mathrm W,F_d}(s,H_d,\psi_{F_d})} .
\end{equation}
By Brauer's theorem, \(H_d\) is an integral combination of representations \(\Ind_{W_K}^{W_{F_d}}\lambda\), where \(K/F_d\) is a finite separable extension and \(\lambda\) is a character of \(W_K\) of finite order. Since \(\Ind_{W_K}^{W_{F_d}}\lambda\otimes(\theta-1)=\Ind_{W_K}^{W_{F_d}}\bigl(\lambda\theta|_{W_K}-\lambda\bigr)\), a second application of (W5) shows that the right-hand side of \eqref{eq:projection} is a product of integral powers of quotients
\[
 \frac{\gamma_{\mathrm W,K}(s,\lambda\,\theta|_{W_K},\psi_K)}{\gamma_{\mathrm W,K}(s,\lambda,\psi_K)} .
\]
The cardinality of the residue field of such a field \(K\) is a power of \(q^{d}\), hence is congruent to \(1\) modulo \(\ell\), and \(\theta|_{W_K}\) has order dividing \(\ell\). By Lemma~\ref{lem:Tate}, each of these quotients is an \(\ell\)-unit with reduction \(1\). Therefore
\[
 \overline{\gw(s,H\otimes T_\ell,\psi)}=\overline{\gw(s,H\otimes T_0,\psi)} .
\]

The representation \(T_0\) is the sum of the unramified characters \(\chi_\zeta\), where \(\zeta\) runs over the \(d\)-th roots of unity in \(\C\). By (W4), \(\gw(s,H\otimes T_0,\psi)\) is the product over \(\zeta\) of the functions obtained from \(\gw(s,H,\psi)\) by substituting \(\zeta X\) for \(X\). Since \(\ell\nmid d\), reduction maps the \(d\)-th roots of unity of \(\C\) bijectively onto those of \(\Fl\), which are the elements \(\bar q^{\,-i}\), \(0\le i<d\), because \(\bar q\) has order \(d\). As \(\gw(s+i,H,\psi)\) is obtained from \(\gw(s,H,\psi)\) by substituting \(q^{-i}X\) for \(X\), this proves \eqref{eq:Weilred}.
\end{proof}

\begin{remark}\label{rem:gammanotepsilon}
It is essential to compare \(\gamma\)-factors rather than \(\varepsilon\)-factors in Lemma~\ref{lem:Tate}. In the last case of its proof, a character of conductor exponent one is congruent to an unramified character; the two \(\varepsilon\)-factors are then monomials of different degrees, and the sign \(-1\) arises from a Gauss sum on one side and from a quotient of \(L\)-factors on the other.
\end{remark}

\subsection{The product identity}\label{sec:productidentity}
The following proposition is the only step of the proof in which the hypothesis \eqref{eq:hyp} is used in rank \(nd\).

\begin{proposition}\label{prop:product}
Let \(\rho_\ell\) be as in Corollary~\ref{cor:lifting}, and let \(U\in\G_r\) have determinant of finite order, where \(2r\le nd\). Then
\begin{equation}\label{eq:product}
 \prod_{i=0}^{d-1}\overline{\left(\frac{\ga(s+i,\rho_\ell\times A(U),\psi)}{\gw(s+i,V\otimes U,\psi)}\right)}=1\qquad\text{in }\Fl(X).
\end{equation}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:orbit}, \(S_\ell=V\otimes T_\ell\) belongs to \(\G_{nd}\), so that \eqref{eq:hyp} applies to the pair \((S_\ell,U)\):
\[
 \ga(s,\Pi_\ell\times A(U),\psi)=\gw(s,V\otimes U\otimes T_\ell,\psi).
\]
The reduction of the left-hand side is given by \eqref{eq:auto} with \(\tau=A(U)\), whose central character \(\det U\) has finite order. The reduction of the right-hand side is given by Proposition~\ref{prop:Weilred} with \(H=V\otimes U\), which has finite image by Lemma~\ref{lem:finiteorder}. All the factors involved are \(\ell\)-units, and the quotient of the two identities is \eqref{eq:product}.
\end{proof}

Observe that \eqref{eq:product} compares \(\rho_\ell\), which depends on \(\ell\), with the representation \(V\), which was fixed before \(\ell\) was chosen; no relation between the individual factors has been used.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We keep the notation of \S\S\ref{sec:tame}--\ref{sec:tworeductions}. Thus \(n\ge2\), the representation \(V\in\G_n\) has determinant \(\omega\) of finite order, and for every sufficiently large index \(j\) we have the prime \(\ell=\ell_j\), the integer \(d=d_j\), the representation \(\Pi_\ell=A(V\otimes T_\ell)\) and a representation \(\rho_\ell\) as in Corollary~\ref{cor:lifting}. We put \(\pi=A(V)\). Recall that \(\rho_\ell\) is a complex representation, by the identification \(\C=\Ql\).

\subsection{Finiteness}\label{sec:finiteness}
For a representation \(H\) of \(\WF\) we write \(a(H)\) for its Artin conductor exponent.

\begin{lemma}\label{lem:finite}
Let \(n\ge1\), let \(\omega\) be a character of \(F^\times\) of finite order and let \(C\ge0\) be a real number. There are only finitely many \(R\in\G_n\) with \(\det R=\omega\) and \(a(R)\le C\).
\end{lemma}
\begin{proof}
Let \(R\) be such a representation. By Lemma~\ref{lem:finiteorder}, \(R\) has finite image. By Jordan's theorem there is an integer \(J(n)\), depending only on \(n\), such that \(R(\WF)\) has an abelian normal subgroup of index at most \(J(n)\). Let \(L/F\) be the corresponding Galois extension. Thus \([L:F]\le J(n)\) and \(R|_{W_L}\) is a sum of characters \(\lambda_1,\dots,\lambda_n\).

We first bound \(L\). Let \(\WF^{u}\), \(u\ge-1\), be the ramification subgroups of \(\WF\) in the upper numbering, so that
\(a(H)=\int_{-1}^{\infty}\operatorname{codim}H^{\WF^{u}}\,du\) for every representation \(H\). If \(\WF^{u}\) acted nontrivially on \(R\) for some \(u>C\), we would get \(a(R)\ge u+1>C\). Hence \(\WF^{u}\subset\ker R\subset W_L\) for all \(u>C\). It follows that these groups act trivially on \(P_L=\Ind_{W_L}^{\WF}1\) and on \(R\otimes P_L\), so that
\[
 a(P_L)\le(1+C)J(n),\qquad a(R\otimes P_L)\le n(1+C)J(n).
\]
By the conductor--discriminant formula, the discriminant \(\mathfrak d_{L/F}\) of \(L/F\) has valuation \(a(P_L)\le(1+C)J(n)\). Now \(F\) has only finitely many separable extensions of bounded degree and bounded discriminant in a given separable closure. Indeed, for a given ramification index \(e\) and a given unramified subextension \(F'/F\), the Eisenstein polynomials of degree \(e\) over \(F'\) whose discriminant has valuation at most a given bound form a compact set, on which the isomorphism class of the extension generated by a root is locally constant by Krasner's lemma. Hence \(L\) belongs to a finite set of extensions depending only on \(n\) and \(C\).

We next bound the restriction of \(R\) to \(\IF\), for a given \(L\). For each \(i\), the representation \(\Ind_{W_L}^{\WF}\lambda_i\) is a direct summand of \(\Ind_{W_L}^{\WF}(R|_{W_L})=R\otimes P_L\). By the formula for the conductor of an induced representation,
\[
 v_F(\mathfrak d_{L/F})+f(L/F)\,a_L(\lambda_i)=a\bigl(\Ind_{W_L}^{\WF}\lambda_i\bigr)\le n(1+C)J(n),
\]
where \(a_L\) is the conductor exponent over \(L\). By local class field theory, the characters \(\lambda_i\) are therefore trivial on an open subgroup \(I'\) of the inertia group \(I_L\) which depends only on \(L\), \(n\) and \(C\). The kernel of \(R|_{\IF}\) is a normal subgroup of \(\IF\) containing \(I'\); hence it contains the intersection \(I''\) of the conjugates of \(I'\) in \(\IF\), which is an open normal subgroup of \(\IF\). So \(R|_{\IF}\) is a representation of the finite group \(\IF/I''\), and there are only finitely many possibilities for its isomorphism class.

Finally, let \(R,R'\in\G_n\) have isomorphic restrictions to \(\IF\). Then \(\Hom_{\IF}(R,R')\) is a nonzero finite-dimensional representation of \(\WF/\IF\), and an eigenvector of \(\Phi\) in it, with eigenvalue \(z\), is a nonzero homomorphism \(R\chi_z\to R'\) of representations of \(\WF\). Hence \(R'\simeq R\chi_z\). If moreover \(\det R=\det R'\), then \(z^{n}=1\). This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:cond}
Let \(R_\ell\in\G_n\) be the representation with \(A(R_\ell)=\rho_\ell\). Then
\[
 \det R_\ell=\omega\qquad\text{and}\qquad a(R_\ell)=a(V).
\]
\end{lemma}
\begin{proof}
The first equality holds because \(\rho_\ell\) has central character \(\omega\). For the second, we apply Proposition~\ref{prop:product} to the trivial character \(U=1\). Since \(n\ge2\), the hypothesis \eqref{eq:hyp} applies to the pair \((R_\ell,1)\) and gives \(\ga(s,\rho_\ell\times1,\psi)=\gw(s,R_\ell,\psi)\). As \(R_\ell\) and \(V\) are irreducible of dimension at least \(2\), they have no nonzero vector fixed by \(\IF\); their \(L\)-factors and those of their duals are trivial, and
\[
 \frac{\gw(s,R_\ell,\psi)}{\gw(s,V,\psi)}=\frac{\ew(s,R_\ell,\psi)}{\ew(s,V,\psi)}=c\,X^{a(R_\ell)-a(V)}
\]
by \eqref{eq:exponent}, where \(c\) is an \(\ell\)-unit by Lemma~\ref{lem:arithcoeff}. The left-hand side of \eqref{eq:product} is therefore a monomial of degree \(d\,(a(R_\ell)-a(V))\) in \(\Fl(X)\). Hence \(a(R_\ell)=a(V)\).
\end{proof}

\subsection{Identification of the reduction}\label{sec:identification}
The following theorem provides the compatibility of \(A\) with reduction modulo \(\ell\) which is needed here. It concerns the specific representations \(A(V\otimes T_\ell)\), whose ranks are unbounded.

\begin{theorem}\label{thm:reduction}
Let \(V\in\G_n\), \(n\ge2\), have determinant of finite order, and let \(\pi=A(V)\). For all sufficiently large \(j\), with \(\ell=\ell_j\) and \(d=d_j\), every representation \(\rho_\ell\) as in Corollary~\ref{cor:lifting} is isomorphic to \(\pi\). In particular \(\red(\pi)\) is supercuspidal and
\begin{equation}\label{eq:identified}
 \red\bigl(A(V\otimes T_\ell)\bigr)\simeq\St\bigl(\red(\pi),d\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Suppose the contrary. Then there is an infinite set of indices \(j\) for each of which some representation \(\rho_{\ell_j}\) as in Corollary~\ref{cor:lifting} is not isomorphic to \(\pi\). For these \(j\), let \(R_j\in\G_n\) be the representation with \(A(R_j)=\rho_{\ell_j}\). By Lemma~\ref{lem:cond} we have \(\det R_j=\omega\) and \(a(R_j)=a(V)\), so that the \(R_j\) belong to a finite set by Lemma~\ref{lem:finite}. Passing to an infinite subset of indices, we may assume that \(R_j=R\) is independent of \(j\). Put \(\rho=A(R)\); thus \(\rho_{\ell_j}\simeq\rho\) for all these \(j\), and \(\rho\not\simeq\pi\).

Let \(r\le n/2\) and let \(U\in\G_r\) have determinant of finite order. Since \(r<n\), the \(L\)-factors of the pairs \((\rho,A(U))\) and \((V,U)\) and of the dual pairs are trivial, by \eqref{eq:cuspL} and \eqref{eq:poles}. By Proposition~\ref{prop:equiv}(2), applied to \((R,U)\) and to \((V,U)\),
\begin{equation}\label{eq:smallratio}
 R_U(X)=\frac{\ga(s,\rho\times A(U),\psi)}{\gw(s,V\otimes U,\psi)}=c_UX^{k_U},\qquad c_U\in\Q(\mu_\infty)^\times,\quad|c_U|=1 .
\end{equation}
The function \(R_U\) does not depend on \(j\). Since \(2r\le n\le nd\), Proposition~\ref{prop:product} shows that \(R_U\) satisfies \eqref{eq:power} for every index \(j\) of our infinite set. By Lemma~\ref{lem:extract}, \(R_U=1\). Together with \eqref{eq:hyp} for the pair \((V,U)\), this gives
\[
 \ga(s,\rho\times A(U),\psi)=\gw(s,V\otimes U,\psi)=\ga(s,\pi\times A(U),\psi).
\]
Every supercuspidal representation of \(G_r\) is an unramified twist of a representation \(A(U)\) with \(\det U\) of finite order, by Lemma~\ref{lem:finiteorder}(1) and Lemma~\ref{lem:twists}. By (R2), the representations \(\rho\) and \(\pi\) thus have the same \(\gamma\)-factors against all supercuspidal representations of \(G_r\), for every \(r\le n/2\). They also have the same central character \(\omega\). Theorem~\ref{thm:converse} gives \(\rho\simeq\pi\), a contradiction. The last assertion follows from Corollary~\ref{cor:lifting}.
\end{proof}

\subsection{End of the proof}\label{sec:end}
Part (1) of Theorem~\ref{thm:main} is Lemma~\ref{lem:twists}. We prove part (2). By Lemma~\ref{lem:finiteorder}(3) we may assume that \(\psi'=\psi\) and that \(V\in\G_n\) and \(U\in\G_r\) have determinants of finite order. The \(L\)-factors agree by Lemma~\ref{lem:L}, applied to \((V,U)\) and to \((V^\vee,U^\vee)\), together with Lemma~\ref{lem:twists}. In view of \eqref{eq:gamma}, it remains to prove that the quotient
\begin{equation}\label{eq:allratio}
 E_{V,U}(X)=\frac{\ga(s,A(V)\times A(U),\psi)}{\gw(s,V\otimes U,\psi)}=\frac{\ea(s,A(V)\times A(U),\psi)}{\ew(s,V\otimes U,\psi)}
\end{equation}
is equal to \(1\). If \(n=r=1\), this is (R4). If exactly one of \(n\), \(r\) is equal to \(1\), it is the hypothesis \eqref{eq:hyp}, by the symmetry of the factors on both sides. We may therefore assume that \(n\ge2\) and \(r\ge2\); the argument below only uses \(n\ge2\).

By Proposition~\ref{prop:equiv}(2), \(E_{V,U}(X)=cX^{k}\) with \(k\in\Z\), \(c\in\Q(\mu_\infty)^\times\) and \(|c|=1\). Let \(j\) be so large that \(2r\le nd_j\) and that the conclusion of Theorem~\ref{thm:reduction} holds. Then we may take \(\rho_\ell=\pi=A(V)\) in Proposition~\ref{prop:product}, which gives
\[
 \prod_{i=0}^{d-1}\overline{E_{V,U}(q^{-i}X)}=1\qquad\text{in }\Fl(X),\quad\ell=\ell_j,\ d=d_j .
\]
This holds for all sufficiently large \(j\), and Lemma~\ref{lem:extract} gives \(E_{V,U}=1\). This completes the proof of Theorem~\ref{thm:main}. \qed

\begin{remark}\label{rem:roles}
The two uses of the hypothesis \eqref{eq:hyp} in the last two subsections should be distinguished. In Theorem~\ref{thm:reduction}, the converse theorem and the hypothesis in ranks \((n,r)\) with \(2r\le n\) identify the representation \(\rho_\ell\). The local factors of the pairs outside the half-rank range are then supplied by the hypothesis in ranks \((nd,r)\).
\end{remark}

\begin{remark}\label{rem:padding}
The shape of \eqref{eq:identified} is forced by the structure of cuspidal representations modulo \(\ell\). Under the assumptions \eqref{eq:coprime}, \(\ell\) does not divide \(q^{i}-1\) for \(1\le i\le n\), so that every integral supercuspidal representation of \(G_n\) has supercuspidal reduction, by Lemma~\ref{lem:blocks}: in the notation of \S\ref{sec:levelzero}, the order of \(\F_{Q^m}^\times\) is \(q^{i}-1\) with \(i=f(E/F)\,m\le n\). If the reduction of an integral supercuspidal representation \(\Pi\) of a larger group has \(\red(\pi)\) in its supercuspidal support, then by (M5) this support consists of the twists of \(\red(\pi)\) by powers of \(\bar\nu\); in particular it cannot consist of \(\red(\pi)\) and of characters. This is another reason why the rank of \(\pi\) cannot usefully be raised by means of characters.
\end{remark}

\section{Weil--Deligne representations}\label{sec:WD}

In this section we extend Theorem~\ref{thm:main} to arbitrary pairs of irreducible smooth representations. The letter \(N\) is used here only for monodromy operators.

\subsection{The extended correspondence}\label{sec:extended}
A Weil--Deligne representation is a pair \(D=(H,N)\), where \(H\) is a representation of \(\WF\) and \(N\) is a nilpotent endomorphism of the space of \(H\) such that \(H(w)NH(w)^{-1}=\nu(w)N\) for all \(w\in\WF\). It is Frobenius-semisimple if \(H\) is semisimple. For \(V\in\G_n\) and an integer \(a\ge1\), let \(B_a(V)\) be the Weil--Deligne representation with underlying representation
\[
 \bigoplus_{i=0}^{a-1}V\nu^{i},
\]
whose operator \(N\) maps the summand of index \(i\) identically onto the summand of index \(i+1\) for \(i<a-1\) and is zero on the last summand. Every Frobenius-semisimple Weil--Deligne representation is a direct sum of representations \(B_a(V)\), which are unique up to order. Indeed, on the isotypic part of \(H\) attached to an orbit \(\{V\nu^{i}:i\in\Z\}\), whose elements are pairwise non-isomorphic because their determinants differ, the multiplicity spaces form a finite-dimensional graded vector space on which \(N\) induces a nilpotent operator of degree one, and such an operator is a direct sum of graded Jordan blocks, in a unique way up to order.

For a supercuspidal representation \(\pi\) of \(G_n\) and an integer \(a\ge1\), let \(\delta[\pi,a]\) be the essentially square-integrable representation of \(G_{na}\) attached to the segment \((\pi,\pi\nu,\dots,\pi\nu^{a-1})\). It is the unique irreducible quotient of \(\pi\times\pi\nu\times\dots\times\pi\nu^{a-1}\) and the unique irreducible subrepresentation of \(\pi\nu^{a-1}\times\dots\times\pi\nu\times\pi\) \cite{Zel}. Its \emph{exponent} is the real number \(x\) such that \(\delta[\pi,a]\nu^{-x}\) has unitary central character. Given
\[
 D=\bigoplus_{\alpha}B_{a_\alpha}(V_\alpha),
\]
we form the standard module \(\Xi(D)\), which is the product of the representations \(\delta[A(V_\alpha),a_\alpha]\) taken in order of decreasing exponents, and we let \(A(D)\) be its unique irreducible quotient. If a segment precedes another one in the sense of \cite{Zel}, the exponent of the second is strictly larger; thus in \(\Xi(D)\) no segment is placed before a segment which it precedes, and \(A(D)\) is the Langlands quotient attached to the multisegment of \(D\). Over \(\C\) every multisegment is banal in the sense of \cite{MS13}, and \cite[Th\'eor\`eme~1.4]{MS13} shows, together with the bijectivity of the maps \(A_n\), that \(D\mapsto A(D)\) is a bijection from the set of isomorphism classes of \(n\)-dimensional Frobenius-semisimple Weil--Deligne representations onto the set of isomorphism classes of irreducible smooth representations of \(G_n\). The Rankin--Selberg factors of a pair of irreducible smooth representations are, by definition, those of their standard modules \cite[\S9]{JPSS}; these are representations of Whittaker type.

The tensor product of \(D=(H,N)\) and \(D'=(H',N')\) is \((H\otimes H',N\otimes1+1\otimes N')\), the dual of \(D\) is \((H^\vee,-{}^tN)\), and \(D\chi=(H\chi,N)\) for a character \(\chi\). The local factors of \(D\) are defined as follows. Put
\[
 E=H^{\IF},\qquad K=\ker(N|_E),\qquad C=E/K ;
\]
note that \(N\) commutes with \(\IF\) and so preserves \(E\). Then
\begin{equation}\label{eq:WD}
 \LW(s,D)=\det(1-t\Phi\mid K)^{-1},\qquad\ew(s,D,\psi)=\ew(s,H,\psi)\,\det(-t\Phi\mid C),
\end{equation}
and \(\gw(s,D,\psi)\) is defined by \eqref{eq:gamma}.

\begin{theorem}\label{thm:WD}
Suppose that the family \(A=(A_n)_{n\ge1}\) satisfies the hypotheses of Theorem~\ref{thm:main}, and extend it to Frobenius-semisimple Weil--Deligne representations as above. Then:
\begin{enumerate}
\item for every \(D\) and every character \(\chi\) of \(F^\times\), the central character of \(A(D)\) is \(\det D\), and
\[
 A(D\chi)\simeq A(D)\chi,\qquad A(D^\vee)\simeq A(D)^\vee ;
\]
\item for all Frobenius-semisimple Weil--Deligne representations \(D\) and \(D'\) and every nontrivial additive character \(\psi'\) of \(F\),
\begin{align*}
 \LA(s,A(D)\times A(D'))&=\LW(s,D\otimes D'),\\
 \ea(s,A(D)\times A(D'),\psi')&=\ew(s,D\otimes D',\psi'),\\
 \ga(s,A(D)\times A(D'),\psi')&=\gw(s,D\otimes D',\psi').
\end{align*}
\end{enumerate}
\end{theorem}

The proof occupies the rest of this section.

\subsection{Twists, duals and \texorpdfstring{\(L\)}{L}-factors}\label{sec:WDL}
Part (1) follows from Lemma~\ref{lem:twists} and the corresponding properties of the two classifications. For the central character one uses
\[
 \det B_a(V)=(\det V)^{a}\,\nu^{(\dim V)a(a-1)/2},
\]
which is also the central character of \(\delta[A(V),a]\). For the dual, reversing the order of the summands and changing the signs on the summands of odd index gives \(B_a(V)^\vee\simeq B_a(V^\vee\nu^{1-a})\), in agreement with \(\delta[\pi,a]^\vee\simeq\delta[\pi^\vee\nu^{1-a},a]\); and the contragredient of the Langlands quotient of a standard module \(\delta_1\times\dots\times\delta_m\) is the Langlands quotient of \(\delta_m^\vee\times\dots\times\delta_1^\vee\).

We turn to the \(L\)-factors. Let \(V\in\G_n\), \(U\in\G_r\) and \(a,b\ge1\). The Weil--Deligne representation \(B_a(V)\otimes B_b(U)\) is the tensor product of \(V\otimes U\) with the graded algebra
\[
 \C[x,y]/(x^{a},y^{b}),
\]
graded by the total degree, on which \(N\) acts as multiplication by \(x+y\) and \(\WF\) acts on the part of degree \(i\) through \(\nu^{i}\). The cokernel of multiplication by \(x+y\) is \(\C[x]/(x^{\min(a,b)})\). The pairing which sends two elements to the coefficient of \(x^{a-1}y^{b-1}\) in their product is perfect, it pairs the parts of degrees \(i\) and \(a+b-2-i\), and multiplication by \(x+y\) is self-adjoint for it. Hence the kernel of \(x+y\) has dimension one in each degree \(a+b-2-i\), \(0\le i<\min(a,b)\), and is zero in the other degrees. By \eqref{eq:WD},
\begin{equation}\label{eq:segment}
 \LW\bigl(s,B_a(V)\otimes B_b(U)\bigr)=\prod_{i=0}^{\min(a,b)-1}\LW(s+a+b-2-i,V\otimes U).
\end{equation}
By \cite[Theorem~8.2]{JPSS}, the factor \(\LA(s,\delta[\pi,a]\times\delta[\tau,b])\) is given by the same product, with \(\LA(s+a+b-2-i,\pi\times\tau)\) in place of \(\LW(s+a+b-2-i,V\otimes U)\). By Lemma~\ref{lem:L}, the \(L\)-factors of \(B_a(V)\otimes B_b(U)\) and of the pair \((\delta[A(V),a],\delta[A(U),b])\) are thus equal. The \(L\)-factor of a pair of standard modules is the product of the \(L\)-factors of the pairs of their essentially square-integrable factors \cite[Theorem~9.5]{JPSS}, and \(\LW\) is multiplicative with respect to direct sums. This proves the first identity of part (2). By part (1), it also holds for the pair \((D^\vee,D'^\vee)\).

\subsection{\texorpdfstring{\(\gamma\)}{gamma}- and \texorpdfstring{\(\varepsilon\)}{epsilon}-factors}\label{sec:WDeps}
On the Weil side, the \(\gamma\)-factor of a Weil--Deligne representation \(D=(H,N)\) depends only on \(H\):
\begin{equation}\label{eq:monodromy}
 \gw(s,D,\psi)=\gw(s,H,\psi).
\end{equation}
To see this, keep the notation of \eqref{eq:WD}. The space of \(\IF\)-invariants of \(H^\vee\) is the dual of \(E\), and the kernel of \({}^tN\) on it is the dual of \(E/NE\). The map \(N\) induces an isomorphism \(C\to NE\) which transforms \(\Phi|_C\) into \(q\,\Phi|_{NE}\). Hence
\begin{align*}
 \frac{\LW(s,H)}{\LW(s,D)}&=\det(1-t\Phi\mid C)^{-1},\\
 \frac{\LW(1-s,D^\vee)}{\LW(1-s,H^\vee)}&=\det\bigl(1-q^{-1}t^{-1}\Phi^{-1}\mid NE\bigr)=\det\bigl(1-t^{-1}\Phi^{-1}\mid C\bigr),
\end{align*}
and therefore
\[
 \frac{\gw(s,D,\psi)}{\gw(s,H,\psi)}=\det(-t\Phi\mid C)\,\frac{\det(1-t^{-1}\Phi^{-1}\mid C)}{\det(1-t\Phi\mid C)}=1 .
\]

Let now \(D=\bigoplus_\alpha B_{a_\alpha}(V_\alpha)\) and \(D'=\bigoplus_\beta B_{b_\beta}(U_\beta)\). By \eqref{eq:monodromy}, (W1) and (W4),
\begin{equation}\label{eq:WDgammaW}
 \gw(s,D\otimes D',\psi)=\prod_{\alpha,\beta}\ \prod_{i=0}^{a_\alpha-1}\ \prod_{j=0}^{b_\beta-1}\gw(s+i+j,V_\alpha\otimes U_\beta,\psi).
\end{equation}
On the other side, the \(\gamma\)-factor of the pair of standard modules \((\Xi(D),\Xi(D'))\) is the product of the \(\gamma\)-factors of the pairs of their essentially square-integrable factors, by \eqref{eq:mult}. For supercuspidal representations \(\pi\) and \(\tau\), the representation \(\delta[\pi,a]\) is the generic irreducible subquotient of \(\pi\nu^{a-1}\times\dots\times\pi\), and similarly for \(\delta[\tau,b]\), so that \eqref{eq:subq} and \eqref{eq:mult}, applied in both variables, give
\[
 \ga\bigl(s,\delta[\pi,a]\times\delta[\tau,b],\psi\bigr)=\prod_{i=0}^{a-1}\prod_{j=0}^{b-1}\ga(s+i+j,\pi\times\tau,\psi).
\]
Hence \(\ga(s,A(D)\times A(D'),\psi)\) is given by the right-hand side of \eqref{eq:WDgammaW} with \(\ga(s+i+j,A(V_\alpha)\times A(U_\beta),\psi)\) in place of \(\gw(s+i+j,V_\alpha\otimes U_\beta,\psi)\). By Theorem~\ref{thm:main}, the two products are equal, for every nontrivial additive character. This proves the identity for \(\gamma\)-factors. The identity for \(\varepsilon\)-factors follows from it, from \eqref{eq:gamma}, and from the equality of the \(L\)-factors of the pairs \((D,D')\) and \((D^\vee,D'^\vee)\) proved in \S\ref{sec:WDL}. This completes the proof of Theorem~\ref{thm:WD}. \qed

\section*{Acknowledgments}
The author posed the problem and directed ChatGPT in developing the purely local proof that compatibility for half-rank twists implies compatibility for all pairs. The author also used ChatGPT to test and refine the arguments, suggest simplifications, identify errors, and assist with the exposition.

\end{document}